\documentclass[11pt,letterpaper,oneside]{article}
\usepackage[letterpaper,margin=1in]{geometry}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{amsmath,amssymb,mathtools,mathrsfs}
\usepackage{newtxtext,newtxmath}
\usepackage{booktabs,adjustbox,graphicx,xurl}
\usepackage[dvipsnames]{xcolor}
\usepackage[unicode,colorlinks=true,linkcolor=MidnightBlue,urlcolor=MidnightBlue,
  pdfauthor={Zibo Diao (Tsinghua University)},pdftitle={A Single-Copy Gap for Tensor Support Functionals on the Boundary}]{hyperref}
\usepackage{bookmark}
\usepackage{enumitem}
\setlist{itemsep=3pt,topsep=4pt}
\allowdisplaybreaks
\newsavebox{\formulabox}
\newcommand{\fitmath}[1]{%
  \sbox{\formulabox}{$\displaystyle #1$}%
  \ifdim\wd\formulabox>.885\linewidth
    \resizebox{.885\linewidth}{!}{\usebox{\formulabox}}%
  \else\usebox{\formulabox}\fi}
\newcommand{\maketitlepage}[2]{%
  \thispagestyle{empty}
  \pdfbookmark[1]{Title and abstract}{cover}
  \begin{center}
  \vspace*{0.36in}
  {\LARGE\bfseries #1\par}
  \vspace{1.1em}
  {\large Zibo Diao\\[4pt]{\normalsize Tsinghua University}\par}
  \vspace{1.25em}
  {\large\bfseries Abstract\par}
  \end{center}
  \noindent #2\par
  \clearpage}
\begin{document}
\pagenumbering{roman}
\maketitlepage{A Single-Copy Gap for Tensor\\[3pt]Support Functionals on the Boundary}{We disprove the boundary equality conjecture of Alman, Li, and Pratt for Strassen's upper and lower support functionals. Over every field, a single \(3\times 8\times 3\) tensor, stable in the sense of matrix-space expansion, has upper value \(3^\rho 8^{1-\rho}\) and lower value \(2^\rho 5^{1-\rho}+3^{1-\rho}\) at weights \((\rho,1-\rho,0)\). The values differ for every \(0<\rho<1\).

Although the third marginal carries no entropy weight, the third dimension bounds the degrees of the bipartite graph obtained from maximal support. We turn this constraint into a sharp rectangular entropy bound and a divisibility obstruction. In contrast, every square semistable matrix space admits a perfect matching of maximal entries, even with the ordered slices fixed in advance.

We also characterize equality through semistable quotients, prove universal equality when the zero-weight factor has dimension at most two, and classify the formats exhibiting a generic gap over algebraically closed fields of arbitrary characteristic.}
\clearpage
\pagenumbering{arabic}
\setlength{\emergencystretch}{6em}
\tolerance=1500

\section{Introduction}

Consider a three-dimensional array over a field. Choose a probability distribution on its nonzero entries and measure the entropy of each of its three coordinate marginals. A weighted sum of these entropies measures how widely the distribution spreads across the coordinates that receive positive weight.

There are two ways to turn this optimization into a basis-independent tensor functional. The upper support functional minimizes, over choices of bases, the maximum weighted entropy attainable on the full support. The lower support functional instead maximizes over ordered bases, but permits distributions only on entries that are maximal in the coordinatewise partial order. Both functionals exponentiate the resulting entropy.

The difference between these optimizations is especially intriguing on the boundary of the parameter simplex. When the third weight is zero, projecting the support onto the first two coordinates loses no relevant entropy. The problem becomes one of distributing mass on a bipartite graph. For full support, subspace expansion characterizes when every choice of bases permits uniform marginals. Might the same expansion condition allow some choice of bases whose maximal entries also support uniform marginals?

Conjecture 8.14 in Section 8.5 of the long version of Alman, Li, and Pratt [1] asks, more generally, whether the upper and lower support functionals coincide on the boundary over algebraically closed fields.

\subsection{A stable counterexample}

The answer is negative. Theorem 1 gives an explicit tensor \(T\) of format \(3\times 8\times 3\), defined over every field, such that for all \(0\leq\rho\leq 1\),
\[\fitmath{\begin{aligned}
\zeta^{(\rho,1-\rho,0)}(T)
&=3^\rho 8^{1-\rho},\\
\zeta_{(\rho,1-\rho,0)}(T)
&=2^\rho 5^{1-\rho}+3^{1-\rho}.
\end{aligned}}\]
The second expression is strictly smaller for every \(0<\rho<1\).

The obstruction is a counting argument. In any ordered bases, fixing the first and third coordinates leaves room for at most one maximal entry. Thus each of the three rows of the projected maximal support has at most three neighbors. Some two rows must together have at most five neighbors: otherwise all three rows would have degree three and their neighborhoods would be disjoint, requiring nine columns.

Uniform marginals would therefore require routing mass \(2/3\) through columns of total capacity at most \(5/8\). This is impossible.

The tensor is chosen so that its full support, in every choice of bases, admits uniform marginals. In fact, its associated matrix space is stable. The gap thus occurs within a single stable rectangular block; incompatible choices of bases across different semistable quotients are not needed.

The counting obstruction also determines the exact lower value. It yields an entropy bound associated with blocks of dimensions \((2,5)\) and \((1,3)\), and a particular basis realizes two balanced components of precisely these dimensions.

At the two endpoints of the edge, both functionals equal the corresponding flattening rank. Consequently, the endpoints are exactly the parameters on this edge at which equality holds for every nonzero tensor. Permuting the factors gives the same conclusion on each edge of the parameter simplex.

\subsection{When a matching suffices}

Write a tensor as a family of linear maps \(A_1,\ldots,A_p:X\to Y\), where \(\dim X=n\) and \(\dim Y=m\). For \(L\leq X\), write
\[\fitmath{\mathcal A L=\sum_{k=1}^p A_kL.}\]
The matrix space is semistable if
\[\fitmath{\dim\mathcal A L\geq \frac mn\dim L
\qquad(L\leq X).}\]

The rectangular counterexample contrasts with a positive result for square matrix spaces. Theorem 3 shows that if \(n=m\) and the matrix space is semistable, then one can choose ordered bases of \(X\) and \(Y\) so that the projection of the maximal support contains a perfect matching. The ordered third-factor basis can be fixed arbitrarily in advance. In particular, the result applies even when every linear combination of the slices is singular.

The proof assigns integer potentials to basis coordinates and optimizes them jointly with the bases. The blocks on which the potential inequalities are tight retain the original expansion condition. Carefully chosen costs first separate parallel arrows and then eliminate cycles, reducing the problem to a matching construction on a forest.

This argument gives an exact rectangular min-max theorem as well. For any fixed ordered third-factor basis, the largest ordinary matching obtainable from maximal support by changing the first two bases has size
\[\fitmath{\min_{L\leq X}
\bigl(n-\dim L+\dim\mathcal A L\bigr).}\]
Ordinary matching is sufficient in the square case, but it does not enforce the unequal marginal capacities required in a rectangle.

\subsection{Equality, rectangular dimensions, and generic tensors}

We give three further descriptions of the distinction between full and maximal support.

First, Theorem 2 characterizes equality using a filtration into semistable quotients of nondecreasing expansion ratios. Equality holds at one interior point of the edge if and only if there exists a common ordered third-factor basis for which every quotient admits a balanced maximal-support projection. When this happens, a single choice of bases realizes equality throughout the closed edge. For a fixed tensor, equality therefore cannot hold on only part of the open edge.

Second, suppose
\[\fitmath{(p-1)n<m\leq pn,
\qquad a=m-(p-1)n.}\]
A balanced maximal-support projection requires \(a\mid n\). Theorem 6 strengthens this divisibility obstruction to a sharp entropy bound for every tensor of the given format. We construct stable families attaining the bound, and identify an interval in which every semistable matrix space attains it with any prescribed third-factor basis.

We also prove that if \(p\leq 2\), then equality holds for every tensor, again with the third-factor basis fixed arbitrarily.

Third, over any algebraically closed field, we give a complete generic classification. Assume \(n\leq m\) and \(p\geq 3\). A generic tensor has a strict gap throughout the open edge if and only if
\[\fitmath{(p-1)n<m<pn,
\qquad m-(p-1)n\nmid n.}\]
Here generic means on a nonempty Zariski open subset of the tensor space. We also compute the generic lower functional in every format. The generic classification is not a classification of individual tensors: even a square format that generically exhibits equality can contain tensors with a strict gap.

\subsection{Relation to prior work}

Alman, Li, and Pratt [1] study the edge of the asymptotic spectrum of tensors. Their Lemma 8.3 concerns projection of full support when a weight vanishes. Their characterization of balanced support relates uniform marginals to matrix-space semistability, and their Corollary 8.8 computes the upper support functional from a Harder--Narasimhan filtration. We give self-contained proofs of the versions of these facts needed here.

The distinction between full support and maximal support is essential. Projection eliminates the zero-weight marginal from the entropy objective, but it does not eliminate the third coordinate from the partial order defining maximal entries. The basis-shifting theorem in [1], which assumes an infinite field and controls column-rank increments and spans, is not used to infer any balancing property of maximal support.

The single-copy equality asked for in [1, Conjecture 8.14] must also be distinguished from the regularized equality in [1, Proposition 8.15],
\[\fitmath{\lim_{N\to\infty}
\zeta_\theta(T^{\otimes N})^{1/N}
=\zeta^\theta(T).}\]
Under the hypotheses of that proposition, our example exhibits a strict difference between the single-copy lower functional and its regularization. Our proofs do not use the regularized identity or infer single-copy witnesses from tensor powers.

Over the complex numbers, Sakabe, Do\u{g}an, and Walter [2, Theorem I.1] identify the quantum functional with the upper support functional. The latter optimizes over full support, not maximal support. Barez [3, Theorems A and B] studies preservation of geometric semistability under grouped Kronecker products and identifies the upper support functional over an algebraic closure through weighted asymptotic slice rank. Neither identification asserts equality with the single-copy lower functional.

Except for the generic classification, our arguments use finite-dimensional linear algebra, finite bipartite graphs, integer potentials, and real probability distributions. The generic classification additionally uses elementary algebraic arguments valid in arbitrary characteristic.

\section{Supports, expansion, and entropy}

\subsection{Tensors and ordered bases}

Let \(\mathbb F\) be an arbitrary field, and let
\[\fitmath{0\ne T\in U\otimes V\otimes W}\]
be a tensor of finite-dimensional vector spaces. Set
\[\fitmath{X=U^*,\qquad Y=V,\qquad Z=W^*,}\]
and write
\[\fitmath{n=\dim X,\qquad m=\dim Y,\qquad p=\dim Z.}\]
We identify \(T\) with the linear map
\[\fitmath{C:X\otimes Z\longrightarrow Y.}\]
For \(z\in Z\), define \(A_zx=C(x\otimes z)\). For every subspace \(L\leq X\), let
\[\fitmath{\mathcal A L
=\operatorname{span}_{\mathbb F}
\{A_zx:x\in L,\ z\in Z\}.}\]

We call the associated matrix space \textbf{semistable} if
\[\fitmath{\dim\mathcal A L\geq\frac mn\dim L
\qquad(L\leq X).}\tag{1}\]
We call it \textbf{stable} if \(\mathcal A X=Y\) and the inequality is strict for every nonzero proper subspace of \(X\).

Choose ordered bases
\[\fitmath{\mathbf x=(x_1,\ldots,x_n),\quad
\mathbf y=(y_1,\ldots,y_m),\quad
\mathbf z=(z_1,\ldots,z_p).}\]
Writing \(B=(\mathbf x,\mathbf y,\mathbf z)\), define the coefficients by
\[\fitmath{A_{z_k}x_i=\sum_{j=1}^m a_{ijk}y_j.}\]
These choices are equivalent to choosing ordered bases of the three tensor factors, using dual bases on the first and third factors.

Write \([r]=\{1,\ldots,r\}\). The support is
\[\fitmath{\Phi_B=\{(i,j,k):a_{ijk}\ne0\}.}\]
We use the product order
\[\fitmath{(i,j,k)\preceq(i',j',k')
\quad\Longleftrightarrow\quad
i\leq i',\ j\leq j',\ k\leq k'.}\]
Let \(M_B=\operatorname{Max}\Phi_B\) be the set of maximal elements.

For a nonempty finite set \(\Psi\subseteq[n]\times[m]\times[p]\), let \(\mathcal P(\Psi)\) denote the real probability distributions on \(\Psi\), and define
\[\fitmath{h_\theta(\Psi)=
\max_{P\in\mathcal P(\Psi)}
\sum_{\ell=1}^3\theta_\ell H_2(P_\ell),}\]
where \(P_\ell\) is the \(\ell\)-th marginal. All entropies and logarithms are in base two, with \(0\log_2 0=0\).

Throughout the paper,
\[\fitmath{\theta=(\rho,1-\rho,0),
\qquad 0\leq\rho\leq1.}\]
The lower and upper support functionals are
\[\fitmath{\begin{aligned}
\zeta_\theta(T)&=\max_B 2^{h_\theta(M_B)},\\
\zeta^\theta(T)&=\min_B 2^{h_\theta(\Phi_B)}.
\end{aligned}}\]
Both extrema are attained. A fixed format has only finitely many possible supports, and the probability simplex on each nonempty support is compact. No topological assumption on the field is needed.

\subsection{Projection and prescribed marginals}

For a set of triples \(\Psi\), let
\[\fitmath{G(\Psi)=\pi_{12}(\Psi)\subseteq[n]\times[m].}\]
We regard this projection as a bipartite graph, with the first coordinates called rows and the second coordinates called columns.

Since the third weight vanishes,
\[\fitmath{h_\theta(\Psi)
=\max_{Q\in\mathcal P(G(\Psi))}
\bigl\{\rho H_2(Q_1)+(1-\rho)H_2(Q_2)\bigr\}.}\]
Indeed, one direction follows by projection. Conversely, choosing one preimage of every projected edge lifts any edge distribution while preserving the first two marginals.

For the lower functional, the graph is
\[\fitmath{G(M_B)=\pi_{12}(\operatorname{Max}\Phi_B),}\]
not the set of maximal elements of \(\pi_{12}(\Phi_B)\). The projection of full support is independent of the third-factor basis, whereas the projection of maximal support need not be.

\textbf{Lemma 1.} Let \(G\subseteq I\times J\) be a finite bipartite graph, and let \(u,v\) be probability vectors on \(I,J\), respectively. There exists a distribution on \(G\) with marginals \(u,v\) if and only if
\[\fitmath{u(S)\leq v(N_G(S))
\qquad(S\subseteq I),}\]
where \(N_G(S)\) is the neighborhood of \(S\).

In particular, both marginals can be uniform if and only if
\[\fitmath{|N_G(S)|\geq\frac{|J|}{|I|}|S|
\qquad(S\subseteq I).}\]

\textbf{Proof.} Necessity follows because all mass leaving \(S\) must enter \(N_G(S)\).

For sufficiency, maximize the total mass of a nonnegative edge flow with row sums at most \(u\) and column sums at most \(v\). A maximum exists by compactness.

Suppose its mass is less than one. Starting from all unsaturated rows, traverse arbitrary edges from rows to columns and positive-flow edges from columns to rows. If an unsaturated column is reachable, increasing the flow along a simple alternating path by a sufficiently small positive amount contradicts maximality.

Otherwise, let \(S\) be the reachable rows. The reachable columns are exactly \(N_G(S)\). They are saturated, and every positive flow entering them comes from \(S\), since the reverse of a positive-flow edge can be traversed. As \(S\) contains an unsaturated row,
\[\fitmath{v(N_G(S))<u(S),}\]
a contradiction. The maximum flow therefore has mass one, forcing every marginal constraint to be tight.

The uniform case follows by substitution. When \(|I|=|J|\), the same augmenting-path argument with unit integer capacities gives a perfect matching. \(\square\)

Call a graph satisfying the uniform-marginal condition in Lemma 1 \textbf{balanced}.

If \(C\) is semistable, then \(G(\Phi_B)\) is balanced in every basis. For a row subset \(S\), let \(L\) be the span of its basis vectors. Then
\[\fitmath{\mathcal A L\subseteq
\operatorname{span}\{y_j:j\in N_{G(\Phi_B)}(S)\}.}\]
Condition (1) gives the required neighborhood inequality.

Conversely, if every full-support projection is balanced, choose bases adapted to any \(L\leq X\) and \(\mathcal A L\leq Y\). The neighborhood inequality for the rows spanning \(L\) gives (1).

In particular, semistability implies
\[\fitmath{\zeta^\theta(T)=n^\rho m^{1-\rho},}\]
since uniform marginals maximize their respective entropies.

\subsection{Entropy on an ordered partition}

The following lemma supplies both quantitative bounds and their equality conditions.

\textbf{Lemma 2.} Partition the rows and columns into nonempty blocks
\[\fitmath{I_1,\ldots,I_r,\qquad J_1,\ldots,J_r.}\]
Set
\[\fitmath{n_s=|I_s|,\qquad m_s=|J_s|,
\qquad\lambda_s=\frac{m_s}{n_s},}\]
and assume \(\lambda_1\leq\cdots\leq\lambda_r\).

Suppose every edge from \(I_s\) to \(J_t\) satisfies \(t\leq s\). Define
\[\fitmath{D_\rho=\sum_{s=1}^r n_s^\rho m_s^{1-\rho}.}\]
Every distribution \(Q\) on the graph satisfies
\[\fitmath{\rho H_2(Q_1)+(1-\rho)H_2(Q_2)
\leq\log_2 D_\rho.}\]

For \(0<\rho<1\), equality holds if and only if all mass lies in the diagonal blocks, block \(s\) has mass
\[\fitmath{w_s=\frac{n_s^\rho m_s^{1-\rho}}{D_\rho},}\]
and the normalized distribution in every diagonal block has uniform row and column marginals. These conditions remain sufficient at the endpoints.

\textbf{Proof.} Let \(u=Q_1\), \(v=Q_2\), and define reference probability vectors
\[\fitmath{u_i^*=\frac{\lambda_s^{1-\rho}}{D_\rho}
\quad(i\in I_s),
\qquad
v_j^*=\frac{\lambda_t^{-\rho}}{D_\rho}
\quad(j\in J_t).}\]
Each vector assigns total mass \(w_s\) to its \(s\)-th block.

For probability vectors \(a,b\) with \(b\) positive, write
\[\fitmath{D_2(a\Vert b)
=\sum_{\ell:a_\ell>0}
a_\ell\log_2\frac{a_\ell}{b_\ell}.}\]
The inequality \(\ln x\leq x-1\) implies \(D_2(a\Vert b)\geq0\), with equality precisely when \(a=b\).

Expanding the two relative entropies gives
\[\fitmath{\begin{aligned}
&\log_2D_\rho-\rho H_2(u)-(1-\rho)H_2(v)\\
={}&\rho D_2(u\Vert u^*)
+(1-\rho)D_2(v\Vert v^*)\\
&+\rho(1-\rho)\sum_{s,t}
Q(I_s\times J_t)\log_2\frac{\lambda_s}{\lambda_t}.
\end{aligned}}\]
The last term is nonnegative because every block carrying mass satisfies \(t\leq s\).

For an interior weight, equality forces \(u=u^*\) and \(v=v^*\). For each prefix of blocks, the total row mass of the prefix then equals its total column mass. Rows in the prefix can send mass only to columns in the prefix. Consequently, later rows cannot send positive mass into the prefix. Applying this argument to every prefix eliminates all off-diagonal mass, even when some consecutive ratios are equal.

The diagonal masses and the conditional marginals now follow from the definitions of \(u^*,v^*\). Conversely, the stated conditions make every term on the right-hand side vanish. \(\square\)

\section{A stable tensor with a single-copy gap}

\textbf{Theorem 1.} Over any field \(\mathbb F\), choose bases \(e_1,e_2,e_3\) of \(U\), \(y_1,\ldots,y_8\) of \(V\), and \(f_1,f_2,f_3\) of \(W\). Define
\[\fitmath{T=\sum_{i,k=1}^3 e_i\otimes C_{ik}\otimes f_k,}\]
where
\[\fitmath{(C_{ik})_{i,k=1}^3=
\begin{pmatrix}
y_8&y_7&y_5\\
y_6&-y_5-y_4&y_3\\
y_4&y_2&y_1
\end{pmatrix}.}\]
The associated matrix space is stable. For every \(0\leq\rho\leq1\),
\[\fitmath{\begin{aligned}
\zeta^{(\rho,1-\rho,0)}(T)
&=3^\rho8^{1-\rho},\\
\zeta_{(\rho,1-\rho,0)}(T)
&=2^\rho5^{1-\rho}+3^{1-\rho}.
\end{aligned}}\]
In particular, \(\zeta_\theta(T)<\zeta^\theta(T)\) for every \(0<\rho<1\).

\textbf{Proof.} Write \(x_i=e_i^*\) and \(z_k=f_k^*\).

\textbf{Full support.} The nine vectors \(C_{ik}\) span \(Y\), and their unique linear relation, up to scaling, is
\[\fitmath{C_{13}+C_{22}+C_{31}=0.}\]
Thus
\[\fitmath{\begin{aligned}
\ker C&=\mathbb Fg,\\
g&=x_1\otimes z_3+x_2\otimes z_2+x_3\otimes z_1.
\end{aligned}}\]
As a two-factor tensor, \(g\) has matrix rank three: its matrix is the reverse identity matrix. This remains true in characteristic two.

If \(L<X\) is a proper subspace, then \(g\notin L\otimes Z\), since the contractions of \(g\) on the second factor span all of \(X\). Hence
\[\fitmath{\dim\mathcal A L=
\begin{cases}
3\dim L,&L<X,\\
8,&L=X.
\end{cases}}\]
This proves stability, since \(3>8/3\).

Every full-support projection is therefore balanced. Lemma 1 and the marginal entropy bounds give
\[\fitmath{\zeta^\theta(T)=3^\rho8^{1-\rho}.}\]

\textbf{An upper bound on maximal support in every basis.} Fix arbitrary ordered bases \(B\) and let \(G=G(M_B)\). For fixed \((i,k)\), there is at most one \(j\) such that \((i,j,k)\in M_B\), because two such triples would be comparable. Consequently,
\[\fitmath{\deg_G(i)\leq3
\qquad(i\in[3]).}\]

Two rows have a combined neighborhood of size at most five. If a row has degree at most two, pair it with any other row. Otherwise, there are nine incidences among eight columns, so two rows share a neighbor.

Let \(I_1\) consist of these two rows, and enlarge their neighborhood to a five-element column set \(J_1\). Let \(I_2,J_2\) be the complements. There is no edge from \(I_1\) to \(J_2\), and the block dimensions are
\[\fitmath{(|I_1|,|J_1|)=(2,5),
\qquad
(|I_2|,|J_2|)=(1,3).}\]
Their expansion ratios satisfy \(5/2<3\). Lemma 2 gives
\[\fitmath{2^{h_\theta(M_B)}
\leq2^\rho5^{1-\rho}+3^{1-\rho}.}\]
Since \(B\) was arbitrary, this bounds the lower functional. Notice that this part of the argument uses only the format and the partial order.

\textbf{Attaining the bound.} Return to the bases in the theorem statement. For each cell \((i,k)\), let \(h_{ik}\) be its largest nonzero output coordinate. The resulting height matrix is
\[\fitmath{(h_{ik})=
\begin{pmatrix}
8&7&5\\
6&5&3\\
4&2&1
\end{pmatrix}.}\]
The heights decrease strictly along every row and every column. If either \(i\) or \(k\) increases without the other decreasing, the largest possible second coordinate decreases. Thus all nine triples \((i,h_{ik},k)\) are maximal. The additional nonzero entry \((2,4,2)\) is dominated by \((2,5,2)\).

The projected maximal support has neighborhoods
\[\fitmath{\begin{aligned}
N(1)&=\{8,7,5\},\\
N(2)&=\{6,5,3\},\\
N(3)&=\{4,2,1\}.
\end{aligned}}\]
The component on the first two rows and their five columns is balanced. Assign mass \(1/5\) to each of the four edges at unshared columns and mass \(1/10\) to each edge at column \(5\). The conditional row marginals are \(1/2,1/2\), and every conditional column marginal is \(1/5\).

The remaining component consists of one row and three columns and is also balanced. Set
\[\fitmath{D=2^\rho5^{1-\rho}+3^{1-\rho}.}\]
Give the first component mass \(2^\rho5^{1-\rho}/D\) and the second component the remaining mass. Lemma 2 gives equality in the preceding upper bound.

\textbf{Strictness.} For \(0<\rho<1\), the function \(x^\rho\) is strictly concave on the positive reals. Since \(2/5\ne1/3\),
\[\fitmath{\begin{aligned}
2^\rho5^{1-\rho}+3^{1-\rho}
&=5\left(\frac25\right)^\rho
+3\left(\frac13\right)^\rho\\
&<8\left(\frac38\right)^\rho\\
&=3^\rho8^{1-\rho}.
\end{aligned}}\]
This proves the theorem. \(\square\)

At the midpoint, the two values are particularly simple:
\[\fitmath{\zeta_{(1/2,1/2,0)}(T)=\sqrt{10}+\sqrt3,
\qquad
\zeta^{(1/2,1/2,0)}(T)=\sqrt{24}.}\]
The strict inequality reduces, upon squaring twice, to \(120<121\).

The example does not require a special choice among surjections with full-rank kernel generator. For any surjection
\[\fitmath{C:\mathbb F^3\otimes\mathbb F^3\longrightarrow\mathbb F^8}\]
whose kernel is generated by a rank-three tensor, changes of the first and third bases bring the kernel to the one used above. Two surjections with the same kernel differ by an output-space isomorphism. Over an algebraically closed field, surjectivity and full rank of the kernel generator hold on a nonempty Zariski open set.

\subsection{The endpoints}

\textbf{Proposition 1.} For every nonzero finite-dimensional three-factor tensor over any field,
\[\fitmath{\zeta_{(1,0,0)}(T)
=\zeta^{(1,0,0)}(T)
=\operatorname{rank}T_{1\mid23}.}\]
The corresponding statements hold at the other two vertices.

\textbf{Proof.} Let \(r\) be the first flattening rank. In every basis, the full support uses at least \(r\) first coordinates. A basis adapted to the flattening kernel makes this number exactly \(r\), proving the upper-functional assertion.

For the lower functional, choose a maximal triple \((i,j_i,k_i)\) for each first coordinate that occurs in the maximal support. Whenever \(i'>i\),
\[\fitmath{a_{i'j_ik_i}=0,}\]
since otherwise \((i,j_i,k_i)\) would not be maximal. The pairs \((j_i,k_i)\) are distinct. In increasing order of the selected first coordinates, they yield a triangular flattening submatrix with nonzero diagonal. The number of selected coordinates is therefore at most \(r\).

For the converse, choose a linear extension of the product order on pairs \((j,k)\). Elimination in the first-factor slice space produces a basis of \(r\) slices with distinct greatest nonzero positions in this extension. Assign these slices to increasing first coordinates in decreasing order of their greatest positions, and use zero slices for the remaining coordinates.

Each chosen greatest position is globally maximal: it cannot be dominated within its own slice, and every later slice has a strictly smaller greatest position. The maximal support thus uses \(r\) first coordinates. \(\square\)

Together, Theorem 1 and Proposition 1 give the universal classification on the specified edge:
\[\fitmath{\begin{gathered}
\zeta_{(\rho,1-\rho,0)}(T)
=\zeta^{(\rho,1-\rho,0)}(T)
\quad\text{for every nonzero }T\\
\Longleftrightarrow\quad \rho\in\{0,1\}.
\end{gathered}}\]

\section{Equality across semistable quotients}

We next characterize equality for an individual tensor. The main issue is that different semistable quotients must use the same ordered third-factor basis.

\subsection{Changes of basis preserving maximal support}

\textbf{Lemma 3.} Fix the ordered basis of \(Z\). Changes of basis of the form
\[\fitmath{\begin{aligned}
x_i'&=c_ix_i+\sum_{h>i}\alpha_{hi}x_h,\\
y_j'&=d_jy_j+\sum_{\ell<j}\beta_{\ell j}y_\ell,
\end{aligned}}\]
where \(c_i,d_j\ne0\), preserve the entire index set \(M_B\).

Moreover, given arbitrary flags in \(X\) and \(Y\), changes of this form can make every member of each flag a coordinate subspace. The index sets spanning these subspaces need not be consecutive.

\textbf{Proof.} Each new coefficient \(a'_{ijk}\) is a linear combination of old coefficients \(a_{h\ell k}\) with \(h\geq i\) and \(\ell\geq j\). The coefficient of \(a_{ijk}\) itself is \(c_i/d_j\ne0\). This follows from the triangular input change and the inverse triangular output change.

Every new nonzero position is therefore dominated by an old nonzero position. At an old maximal position, only its own coefficient can contribute, so it remains nonzero. These two facts imply equality of the maximal-support index sets.

For a flag in \(X\), extend a basis one flag member at a time. When adding a vector, use its smallest nonzero coordinate as a candidate pivot. If this pivot is already occupied, subtract a multiple of the previous pivot vector. Each elimination strictly increases the smallest nonzero coordinate. The vector cannot become zero, since it was chosen outside the span of the previous vectors.

After extending to a basis of \(X\), label the vectors by their pivots. This gives the claimed input change and makes every flag member a coordinate subspace. Using greatest rather than smallest nonzero coordinates as pivots gives the claimed construction in \(Y\). \(\square\)

The analogous change
\[\fitmath{z_k'=e_kz_k+\sum_{\ell>k}\gamma_{\ell k}z_\ell,
\qquad e_k\ne0,}\]
also preserves maximal support. Thus the existence of a maximal-support witness with a fixed third-factor basis depends only on its corresponding ordered flag.

\subsection{Removing unused coordinates}

Let
\[\fitmath{K_0=\bigcap_{z\in Z}\ker A_z,
\qquad R=\mathcal A X.}\]
Consider the reduced map
\[\fitmath{\bar C:(X/K_0)\otimes Z\longrightarrow R.}\]
Both support functionals are unchanged by this reduction.

For the lower functional, apply Lemma 3 to make \(K_0\) and \(R\) coordinate subspaces without changing maximal support. Delete the resulting zero coordinates, retaining the relative order of the others. This gives the maximal support of the reduced tensor. Conversely, any reduced basis can be extended by zero coordinates.

For the upper functional, start with arbitrary original bases. Choose input basis vectors whose images form a basis of \(X/K_0\), and choose output coordinate functionals whose restrictions form a basis of \(R^*\). The resulting coefficient subarray represents the reduced tensor in suitable bases. Its optimal entropy is at most that of the original support. The opposite inequality follows by extending reduced bases with zero coordinates.

We may therefore impose
\[\fitmath{\bigcap_z\ker A_z=0,
\qquad
\mathcal A X=Y}\tag{2}\]
when discussing filtrations.

\subsection{Semistable filtrations and the upper functional}

Consider flags
\[\fitmath{0=X_0\subsetneq X_1\subsetneq\cdots\subsetneq X_r=X}\]
and
\[\fitmath{0=Y_0\subsetneq Y_1\subsetneq\cdots\subsetneq Y_r=Y}\]
such that \(\mathcal A X_s\subseteq Y_s\). The induced quotient maps are
\[\fitmath{C_s:(X_s/X_{s-1})\otimes Z
\longrightarrow Y_s/Y_{s-1}.}\]
Write
\[\fitmath{\begin{aligned}
n_s&=\dim(X_s/X_{s-1}),\\
m_s&=\dim(Y_s/Y_{s-1}),\\
\lambda_s&=m_s/n_s.
\end{aligned}}\]
We require each quotient to be semistable and
\[\fitmath{\lambda_1\leq\cdots\leq\lambda_r.}\tag{3}\]

Such a filtration exists under (2). Among nonzero \(L\leq X\), minimize
\[\fitmath{\frac{\dim\mathcal A L}{\dim L},}\]
and choose a minimizer \(X_1\) of largest dimension. Set \(Y_1=\mathcal A X_1\). The minimum exists because only finitely many dimension pairs occur. Its defining property implies semistability of the first block.

A nonzero subspace of the quotient having expansion ratio at most \(\lambda_1\) would lift to a subspace containing \(X_1\) whose ratio is either smaller than \(\lambda_1\), or equal to it with larger dimension. Indeed, the ratio of the lifted subspace is the dimension-weighted average of the first-block ratio and the quotient ratio. Both alternatives contradict the selection of \(X_1\).

Recursion gives strictly increasing ratios. Condition (2) ensures positive dimensions on both sides of every resulting block. This is the Harder--Narasimhan filtration with the reciprocal slope convention \(\dim X/\dim Y\) used in [1]. Our arguments also allow refinements into semistable blocks of equal ratio.

The following is the upper-functional formula of [1, Corollary 8.8]. We prove the needed version to make explicit how arbitrary, not necessarily adapted, bases enter the statement.

\textbf{Proposition 2.} For every filtration satisfying (2)--(3) and every \(0\leq\rho\leq1\),
\[\fitmath{\zeta^\theta(T)=\sum_{s=1}^r n_s^\rho m_s^{1-\rho}.}\]

\textbf{Proof.} Write the right-hand side as \(D_\rho\). In bases adapted to the filtration, every edge of the full-support projection goes from an input block \(s\) to an output block \(t\leq s\). Lemma 2 gives
\[\fitmath{\zeta^\theta(T)\leq D_\rho.}\]

For the reverse bound, fix arbitrary bases and put
\[\fitmath{a_s=\frac{\lambda_s^{1-\rho}}{D_\rho},
\qquad
b_s=\frac{\lambda_s^{-\rho}}{D_\rho}.}\]
The \(a_s\) are nondecreasing, the \(b_s\) are nonincreasing, and \(a_s=\lambda_s b_s\).

Choose nested pivot sets \(I_{\leq s}\subseteq[n]\) and \(J_{\leq s}\subseteq[m]\) for \(X_s\) and \(Y_s\), respectively. The corresponding coordinate projections are injective on these subspaces, and
\[\fitmath{|I_{\leq s}|=\dim X_s,\qquad
|J_{\leq s}|=\dim Y_s.}\]
The elimination in Lemma 3 constructs such sets. Here we retain the original support and use only the pivot indices.

Assign mass \(a_s\) to each row first appearing in \(I_{\leq s}\) and \(b_s\) to each column first appearing in \(J_{\leq s}\). This defines probability vectors \(u,v\).

For an arbitrary row set \(I\), let \(J=N_{G(\Phi_B)}(I)\), and let \(L,M\) be the corresponding coordinate subspaces. We have \(\mathcal A L\subseteq M\). Define
\[\fitmath{\begin{aligned}
l_s&=\dim(L\cap X_s)-\dim(L\cap X_{s-1}),\\
q_s&=\dim(M\cap Y_s)-\dim(M\cap Y_{s-1}).
\end{aligned}}\]
In the \(s\)-th quotient, the image of \(L\cap X_s\) has dimension \(l_s\), and its arrow images lie in the image of \(M\cap Y_s\), of dimension \(q_s\). Semistability gives
\[\fitmath{q_s\geq\lambda_s l_s.}\]

Injectivity of the pivot projections yields
\[\fitmath{\begin{aligned}
\dim(L\cap X_s)&\leq|I\cap I_{\leq s}|,\\
\dim(M\cap Y_s)&\leq|J\cap J_{\leq s}|.
\end{aligned}}\]
Finite summation by parts, using the opposite monotonicities of \(a_s\) and \(b_s\), gives
\[\fitmath{u(I)\leq\sum_s a_sl_s,
\qquad
v(J)\geq\sum_s b_sq_s.}\]
For example,
\[\fitmath{u(I)=a_r|I|-
\sum_{s<r}(a_{s+1}-a_s)|I\cap I_{\leq s}|,}\]
and replacing the last cardinalities by \(\dim(L\cap X_s)\) gives \(\sum_s a_sl_s\).

Consequently,
\[\fitmath{u(I)\leq\sum_s a_sl_s
\leq\sum_s b_sq_s
\leq v(N_{G(\Phi_B)}(I)).}\]
Lemma 1 supplies a distribution on the original full-support projection with marginals \(u,v\).

Both marginals give block \(s\) mass
\[\fitmath{w_s=\frac{n_s^\rho m_s^{1-\rho}}{D_\rho}.}\]
They are uniform within their respective blocks. Therefore
\[\fitmath{\begin{aligned}
\rho H_2(u)+(1-\rho)H_2(v)
&=H_2(w)+\sum_s w_s
\log_2(n_s^\rho m_s^{1-\rho})\\
&=\log_2D_\rho.
\end{aligned}}\]
This holds in arbitrary bases, proving the reverse bound. \(\square\)

\subsection{A common third-factor flag}

\textbf{Theorem 2.} Fix a filtration satisfying (2)--(3). The following statements are equivalent.

\par\noindent 1. For some \(0<\rho<1\), the equality \(\zeta_\theta(T)=\zeta^\theta(T)\) holds.
\par\noindent 2. There exists one ordered basis of \(Z\) such that, for every quotient \(C_s\), one can choose ordered bases of its first two spaces making its maximal-support projection balanced.
\par\noindent 3. There exists a single triple of ordered bases of the original tensor that simultaneously realizes both extrema and their equality for every \(0\leq\rho\leq1\).

The bases in the third statement are independent of \(\rho\); the optimizing distributions may depend on \(\rho\).

\textbf{Proof.} Begin with arbitrary bases and apply Lemma 3 to adapt the first two bases to the filtration without changing maximal support. The coordinate sets of the blocks need not be consecutive, but every projected edge still goes from some block \(s\) to a block \(t\leq s\). Lemma 2 and Proposition 2 imply
\[\fitmath{\zeta_\theta(T)\leq D_\rho=\zeta^\theta(T).}\tag{4}\]

Suppose the first statement holds. Take bases attaining the lower functional and adapt them as above. At the specified interior weight, the optimal entropy is \(\log_2D_\rho\). By the equality conditions in Lemma 2, the optimal distribution is supported on the diagonal blocks. Each diagonal block has positive mass and uniform conditional marginals.

A globally maximal triple in a diagonal block remains maximal in the corresponding quotient in the induced ordered bases. Otherwise, a dominating triple in that quotient would also dominate it in the original tensor. The conditional distributions thus supply balanced maximal-support projections for all quotients. The third basis has not changed, establishing the second statement.

Now suppose the second statement holds. Lift the chosen quotient bases to \(X\) and \(Y\). Give earlier input blocks larger first coordinates and earlier output blocks smaller second coordinates, preserving the internal orders of all blocks.

Consider a maximal triple of quotient \(s\). If an original-support triple dominates it and has input and output blocks \(s',t'\), the chosen ordering implies
\[\fitmath{s'\leq s,\qquad t'\geq s.}\]
The filtration implies \(t'\leq s'\). Thus \(s'=t'=s\), and maximality within the quotient rules out a distinct dominating triple.

All chosen diagonal maximal triples therefore survive simultaneously as global maximal triples. For any \(\rho\), combine the balanced quotient distributions with the masses \(w_s\) from Lemma 2. The resulting entropy is \(\log_2D_\rho\). The full support in these bases satisfies the same upper bound by Lemma 2. Thus both extrema and their equality are realized in these bases for every weight.

The third statement implies the first. \(\square\)

The reduction preceding Proposition 2 extends the criterion to arbitrary nonzero tensors. In particular, for a fixed tensor and a fixed zero-weight factor, exactly one of the following occurs: equality holds throughout the open edge, or strict inequality holds throughout the open edge.

\section{Perfect matchings in square semistable spaces}

We now prove that a square semistable matrix space always has a balanced maximal-support projection, without changing its ordered slices.

The proof uses a slightly more general bipartite system. This generality will also give a min-max formula for rectangular matching numbers.

\subsection{Integer potentials and tight blocks}

Consider a finite bipartite directed graph with all arrows directed from source vertices to target vertices. Parallel arrows are allowed. Each source \(u\) carries a nonzero finite-dimensional space \(E_u\), each target \(v\) a nonzero finite-dimensional space \(F_v\), and each arrow \(e:u\to v\) a map \(A_e:E_u\to F_v\).

Suppose
\[\fitmath{\sum_u\dim E_u=\sum_v\dim F_v=N}\]
and, for every family of subspaces \(L_u\leq E_u\),
\[\fitmath{\sum_v\dim\left(\sum_{e:u\to v}A_eL_u\right)
\geq\sum_u\dim L_u.}\tag{5}\]
Zero arrows can be discarded.

Give each arrow an arbitrary integer cost \(\omega_e\). Choose bases at all vertices, integer source-coordinate potentials \(a_{u,i}\), and integer target-coordinate potentials \(b_{v,j}\). Require every nonzero coefficient on arrow \(e:u\to v\) to satisfy
\[\fitmath{b_{v,j}-a_{u,i}\leq\omega_e.}\tag{6}\]
Maximize, over both bases and feasible integer potentials, the objective
\[\fitmath{\mathcal D=\sum_{v,j}b_{v,j}-\sum_{u,i}a_{u,i}.}\]

\textbf{Lemma 4.} For \(N>0\), the maximum exists. At any maximizing solution, split each vertex into its equal-potential coordinate spaces. Retain only the nonzero blocks satisfying \(b-a=\omega_e\). The resulting bipartite system still satisfies (5).

\textbf{Proof.} Feasible potentials exist: assign zero to all source coordinates and the minimum arrow cost to all target coordinates.

For any vertex bases, apply (5) to families of coordinate subspaces. The union of the coefficient supports of all arrows satisfies the ordinary Hall condition. It therefore admits a perfect matching of size \(N\). Summing (6) along such a matching gives
\[\fitmath{\mathcal D\leq N\max_e\omega_e.}\]
The set of attainable objective values is a nonempty set of integers bounded above, hence has a maximum.

Fix a maximizing solution and split each vertex into equal-potential spaces. If \(b-a>\omega_e\), the corresponding block must be zero and stays zero under basis changes internal to its two potential spaces.

Suppose the system of tight blocks violates (5). There are subspaces \(L\) in the new source vertices whose tight-block images span subspaces \(M\) in the new target vertices such that
\[\fitmath{\sum\dim L>\sum\dim M.}\]
Change bases within the potential spaces to make these subspaces coordinate subspaces.

Decrease by one the potentials of source coordinates in \(L\) and target coordinates in \(M\), leaving all others unchanged. Every previously strict nonzero block had at least one unit of integer slack. On a previously tight block, the only change that could violate feasibility is an increase of \(b-a\) on an entry from \(L\) to the complement of \(M\). Such entries are zero by the definition of \(M\).

The modified solution is feasible and improves the objective by
\[\fitmath{\sum\dim L-\sum\dim M>0,}\]
contradicting maximality. \(\square\)

There is an order-theoretic benefit to tightness. Within each original source vertex, place the potential spaces in nonincreasing order of \(a\). Within each original target vertex, place them in nondecreasing order of \(b\).

Suppose a nonzero position of a tight block is dominated, in the two matrix coordinates, by another nonzero position of the same arrow. Then
\[\fitmath{\omega_e=b-a\leq b'-a'\leq\omega_e.}\]
Since \(b'\geq b\) and \(a'\leq a\), equality forces \(b'=b\) and \(a'=a\). Thus the dominating position must belong to the same tight block. A two-dimensional maximal position inside a tight block remains maximal in the original arrow.

\subsection{Eliminating cycles}

\textbf{Lemma 5.} If the bipartite system has no parallel arrows and satisfies (5), bases can be chosen at all vertices so that the union of the two-dimensional maximal nonzero positions of the individual arrows contains a perfect matching.

\textbf{Proof.} We first prove the result when the underlying undirected graph is a forest, by induction on \(N\). For \(N=0\), the empty matching suffices.

For \(N>0\), there are no isolated vertices. An isolated source contradicts (5) by taking a nonzero subspace there, and an isolated target contradicts (5) when all source spaces are taken in full. Hence the forest has a leaf.

Suppose first that a leaf is a source \(u\), with unique arrow \(A:E_u\to F_v\). Taking \(L_u=\ker A\) and all other subspaces zero shows that \(A\) is injective. Write \(I=AE_u\).

Delete \(u\), replace \(F_v\) by \(F_v/I\), and compose the remaining arrows entering \(v\) with the quotient map. For any family of remaining source subspaces, apply (5) in the original system with \(L_u=E_u\), then subtract \(\dim E_u=\dim I\) from both sides. This gives (5) for the quotient system.

Apply induction. Lift the quotient basis of \(F_v/I\) to the higher-numbered coordinates of \(F_v\), placing a basis of \(I\) in the lower-numbered coordinates. Choose a basis of \(E_u\) that maps in reverse order to the basis of \(I\). The leaf arrow now contributes an antidiagonal matching. Previously selected maximal positions on arrows entering \(v\) cannot be dominated by entries in the newly added, lower-numbered output coordinates.

Suppose instead that a leaf is a target \(v\), with unique arrow \(A:E_u\to F_v\). Taking all source spaces in full in (5) shows that every target is spanned by its incoming images. Thus \(A\) is surjective.

Set \(K=\ker A\). Delete \(v\), replace \(E_u\) by \(K\), and restrict the remaining outgoing arrows from \(u\). Condition (5) persists because a subspace of \(K\) has zero image in \(F_v\). After applying induction, put the basis of \(K\) in the higher-numbered input coordinates and a basis of a complement in the lower-numbered coordinates. Choose the target basis to obtain an antidiagonal matching on the complement. The added lower-numbered source coordinates cannot dominate the selected positions of the other arrows.

In either case, the matching extends to a perfect matching of the original system. Zero-dimensional vertices and zero arrows arising in the reductions are removed. This proves the forest case.

For a general simple bipartite graph, let \(s\) be the number of nonzero vertices and \(e\) the number of nonzero arrows. Use lexicographic induction on
\[\fitmath{(2N-s,e).}\]
The first coordinate is nonnegative because every vertex space has positive dimension.

If the graph is not a forest, choose an undirected cycle. Give one arrow of that cycle cost one and every other arrow cost zero. Apply Lemma 4.

If a vertex splits into multiple potential spaces, the number of vertices increases, so \(2N-s\) decreases. If no vertex splits, not every arrow of the chosen cycle can be tight. Otherwise, alternately summing the equalities \(b_v-a_u=\omega_e\) around the cycle would give zero on the left and \(1\) or \(-1\) on the right. This argument takes place over the integers, regardless of the characteristic of \(\mathbb F\). At least one arrow is therefore removed, decreasing \(e\).

The new system is still simple: each new vertex has a unique original vertex, and the original graph had at most one arrow between any given pair. Induction supplies a perfect matching of individually maximal positions in the new system. The order property following Lemma 4 lifts these positions to individually maximal positions in the original arrows. \(\square\)

\subsection{Ordered parallel arrows}

\textbf{Theorem 3.} Let
\[\fitmath{A_1,\ldots,A_p:X\longrightarrow Y}\]
be an ordered family of maps over any field, with \(\dim X=\dim Y=N\). If
\[\fitmath{\dim\sum_{k=1}^p A_kL\geq\dim L
\qquad(L\leq X),}\]
then there are ordered bases of \(X,Y\) for which the projection of the maximal support contains a perfect matching.

Neither the order of the arrows nor their linear combinations need to be changed.

More generally, for a bipartite system satisfying (5), with an ordering of the parallel arrows at each vertex pair, one can obtain a perfect matching of positions that are maximal in all three coordinates within their respective vertex pairs.

\textbf{Proof.} Treat the ordered family as parallel arrows between a single source and a single target. For the general statement, perform the following construction separately in the indexing of each original vertex pair.

Give its \(k\)-th arrow cost
\[\fitmath{\omega_k=-k.}\]
Apply Lemma 4. Between any given source and target potential space, at most one arrow can be tight, because \(b-a=-k\) determines \(k\). The retained system is thus simple and satisfies (5).

By Lemma 5, choose ordered bases inside the potential spaces and a perfect matching of individually maximal positions. Concatenate source potential spaces in nonincreasing order of their potentials and target potential spaces in nondecreasing order.

Consider a selected triple \((i,j,k)\). A dominating nonzero triple \((i',j',k')\) in the same original vertex pair would satisfy
\[\fitmath{-k=b_j-a_i
\leq b_{j'}-a_{i'}
\leq-k'\leq-k.}\]
All inequalities must be equalities. Therefore \(k'=k\), \(b_{j'}=b_j\), and \(a_{i'}=a_i\). The purported dominating triple lies in the same potential block of the same arrow. Its existence as a distinct triple contradicts the two-dimensional maximality furnished by Lemma 5.

Every matching position is consequently maximal in all three coordinates within its original vertex pair. \(\square\)

For a square semistable matrix space, putting mass \(1/N\) on each matching edge gives uniform marginals. The full-support characterization and the marginal entropy bounds imply
\[\fitmath{\zeta_\theta(T)=\zeta^\theta(T)=N
\qquad(0\leq\rho\leq1).}\]
This holds with any predetermined ordered third-factor basis.

\subsection{An entirely singular matrix space}

Consider the three-dimensional alternating matrix family
\[\fitmath{A_z=
\begin{pmatrix}
0&-z_3&z_2\\
z_3&0&-z_1\\
-z_2&z_1&0
\end{pmatrix}.}\]
Every \(A_z\) is singular because \(A_zz=0\).

For nonzero \(x\), the map \(z\mapsto A_zx\) has rank two: it annihilates \(x\) and has a nonzero two-by-two minor given by the square of a nonzero coordinate of \(x\), up to sign. Its image is the hyperplane annihilated by the coordinate functional represented by \(x\). Two independent vectors give distinct such hyperplanes, which together span the three-dimensional target. The matrix space is therefore semistable.

In the displayed coordinates, the support consists of the six permutations of \((1,2,3)\). Their coordinate sums are all six, so they are all maximal, and their projection contains a perfect matching. The argument remains valid in characteristic two.

\section{Matching numbers and kernel duality}

\subsection{The ordinary matching number}

Fix the ordered third-factor basis \(\mathbf z\). For a bipartite graph \(G\), let \(\nu(G)\) denote its maximum matching size.

\textbf{Theorem 4.} For every rectangular matrix space over any field,
\[\fitmath{\max_{\mathbf x,\mathbf y}
\nu\bigl(G(M_{(\mathbf x,\mathbf y,\mathbf z)})\bigr)
=
\min_{L\leq X}
\bigl(n-\dim L+\dim\mathcal A L\bigr).}\tag{7}\]
In particular, the optimum on the left is independent of the prescribed ordered basis \(\mathbf z\).

\textbf{Proof.} Let \(r\) denote the right-hand side. For any \(L\leq X\), Lemma 3 makes \(L\) and \(\mathcal A L\) coordinate subspaces without changing maximal support. At most \(n-\dim L\) matching edges can start outside \(L\), and the others use at most \(\dim\mathcal A L\) target coordinates. This proves the upper bound.

For the converse, observe that \(0\leq r\leq\min(n,m)\), using \(L=0,X\) for the upper bounds. Add an auxiliary source \(X'\) of dimension \(m-r\) and an auxiliary target \(Y'\) of dimension \(n-r\).

Retain the original ordered arrows from \(X\) to \(Y\). On each of the other three source-target pairs, add a basis of the corresponding full homomorphism space as arrows, in any order. Omit zero-dimensional auxiliary vertices.

Both sides now have dimension \(n+m-r\). If a family of source subspaces uses a nonzero subspace of \(X'\), its images span the entire target side. If the auxiliary source subspace is zero and \(0\ne L\leq X\), the total image dimension is
\[\fitmath{n-r+\dim\mathcal A L\geq\dim L.}\]
Thus the augmented system satisfies (5).

The general form of Theorem 3 supplies a perfect matching of positions maximal within their original vertex pairs. Among the \(n\) original source coordinates, at most \(n-r\) can match into \(Y'\). At least \(r\) matching edges must therefore lie in the original \(X\)-to-\(Y\) family, where they are maximal for the prescribed order of the original arrows. \(\square\)

\subsection{Capacitated matchings}

For an integer \(0\leq t\leq p\), define \(N_t(C;\mathbf z)\) as the largest number of edges obtainable from a projected maximal support, optimizing over the first two ordered bases, subject to the following capacities: every row is used at most \(t\) times and every column at most once. Thus \(N_1\) is the left-hand side of (7).

Let
\[\fitmath{K=\ker C,\qquad d=\dim K,}\]
and define the restriction map
\[\fitmath{\begin{aligned}
D:X^*\otimes Z^*&\longrightarrow K^*,\\
D(\varphi\otimes\alpha)&=(\varphi\otimes\alpha)|_K.
\end{aligned}}\]
Write
\[\fitmath{\mathbf z^\dagger=(z_p^*,\ldots,z_1^*)}\]
for the reversed dual basis.

\textbf{Theorem 5.} For every field, every \(C\), every ordered basis \(\mathbf z\), and every integer \(0\leq t\leq p\),
\[\fitmath{N_t(C;\mathbf z)
=tn-d+N_{p-t}(D;\mathbf z^\dagger).}\tag{8}\]

\textbf{Proof.} Fix an ordered basis of \(X\). Regard the vectors
\[\fitmath{v_{ik}=C(x_i\otimes z_k)}\]
as a list indexed by cells \((i,k)\in[n]\times[p]\).

Choose a linear extension of the product order that scans larger cells first. Scan the vectors greedily, retaining a vector precisely when it increases the dimension of the previous span. Let \(r_i\) be the number retained in row \(i\).

Use the retained vectors, in order of selection, as the initial part of an output basis and extend to a basis of \(Y\). Every retained cell gives a maximal triple. Indeed, each cell strictly dominating it was scanned earlier, so its vector uses only smaller output indices. The retained cells have distinct output coordinates. Selecting at most \(t\) from each row gives
\[\fitmath{\sum_i\min(t,r_i)}\tag{9}\]
feasible edges.

Conversely, consider any feasible collection of maximal-support edges in arbitrary bases. Choose a maximal triple above each selected edge. Their output coordinates are distinct.

For a cell \(c\), let \(h(c)\) be the greatest nonzero output coordinate of its vector, with \(h(c)=0\) for the zero vector. Define
\[\fitmath{H(c)=\max_{c'\succeq c}h(c').}\]
If a selected cell \(c\) has selected output coordinate \(j\), maximality implies
\[\fitmath{H(c)=j,\qquad H(c')<j\quad(c'\succ c).}\]

Order the cells by nondecreasing \(H\). Within each equal-\(H\) layer, put its selected cell first if one exists, then complete the layer in an order with larger cells first. This is possible because output coordinates are distinct and no cell strictly dominating a selected cell lies in its layer. The resulting order respects the larger-first product order.

When a selected cell is scanned, all previous vectors have highest output coordinate strictly below its selected coordinate. The greedy algorithm must therefore retain it. It follows that \(N_t\) is exactly the maximum of (9) over input bases and larger-first linear extensions.

We now compare the greedy choices for \(C\) and \(D\). Identify their lists of vectors by dual coordinates on the common cell set \(E\), before reversing the orders. For \(S\subseteq E\), let \(r_C(S)\) and \(r_D(S)\) be the corresponding vector ranks. Then
\[\fitmath{r_D(S)=d-|E\setminus S|+r_C(E\setminus S).}\tag{10}\]
Indeed, the common kernel in \(K\) of the coordinate functionals indexed by \(S\) is
\[\fitmath{K\cap\operatorname{span}
\{x_i\otimes z_k:(i,k)\notin S\},}\]
whose dimension is \(|E\setminus S|-r_C(E\setminus S)\).

Taking differences of (10) along successive scanning prefixes shows that if \(C\) is scanned in one order and \(D\) in the reverse order, their greedy selections are complementary. Reversing both dual coordinate bases makes the reversed scan a valid larger-first order.

Indexing corresponding rows together, let \(s_i\) be the row counts for \(D\). Then
\[\fitmath{r_i=p-s_i,\qquad\sum_i s_i=d.}\]
For each row,
\[\fitmath{\min(t,p-s_i)=t-s_i+\min(p-t,s_i).}\]
Summing and maximizing over the corresponding bases and orders proves (8). \(\square\)

\textbf{Corollary 1.} For \(p\geq2\),
\[\fitmath{N_{p-1}(C;\mathbf z)
=
\min_{L\leq X}
\bigl((p-1)(n-\dim L)+\dim\mathcal A L\bigr).}\tag{11}\]

\textbf{Proof.} Apply Theorem 4 to \(D\). For \(M\leq X^*\), let \(L=M^\perp\), and write \(\mathcal D M\) for the span of the images of \(M\) under the arrows of \(D\). Then
\[\fitmath{\begin{aligned}
\dim\mathcal D M
&=d-\dim(K\cap(L\otimes Z))\\
&=d-p\dim L+\dim\mathcal A L.
\end{aligned}}\]
Substituting into (7) for \(D\), using \(n-\dim M=\dim L\), and then applying (8) with \(t=p-1\) gives (11). \(\square\)

If \(C\) is semistable and \(m=(p-1)n\), equation (11) yields \(N_{p-1}(C;\mathbf z)=(p-1)n\). Every row is then used exactly \(p-1\) times and every column exactly once. Uniform mass on these edges gives
\[\fitmath{\zeta_\theta(T)=\zeta^\theta(T)=n^\rho m^{1-\rho}.}\]
This rectangular equality holds for every prescribed ordered third-factor basis.

\section{A sharp entropy bound for rectangular formats}

\subsection{A divisibility obstruction}

For every basis and every tensor of format \(n\times m\times p\), the graph \(G=G(M_B)\) satisfies
\[\fitmath{\deg_G(i)\leq p,\qquad \deg_G(j)\leq p.}\]
The first bound follows from uniqueness of a maximal entry at fixed \((i,k)\); the second follows from uniqueness at fixed \((j,k)\).

Consider a nontrivial connected component with \(u\) rows, \(v\) columns, and \(e\) edges. Connectivity and the degree bounds imply
\[\fitmath{u+v-1\leq e\leq pu,
\qquad
u+v-1\leq e\leq pv.}\]
In particular,
\[\fitmath{\frac vu>p-1
\quad\Longrightarrow\quad
v=(p-1)u+1.}\tag{12}\]
Indeed, the positive integer \(v-(p-1)u\) is at most one.

If \(G\) is balanced, it has no isolated vertices, and the uniform marginals imply that every connected component satisfies
\[\fitmath{\frac un=\frac vm.}\tag{13}\]
The two sides are the total row and column masses of that component.

\textbf{Proposition 3.} Let \(p\geq2\) and
\[\fitmath{(p-1)n<m\leq pn,
\qquad a=m-(p-1)n.}\]
If some ordered bases give a balanced maximal-support projection, then \(a\mid n\).

Consequently, if \(a\nmid n\), every semistable tensor of this format satisfies
\[\fitmath{\zeta_\theta(T)<\zeta^\theta(T)
\qquad(0<\rho<1).}\]

\textbf{Proof.} Equations (12)--(13) imply that every component with \(u\) rows satisfies
\[\fitmath{\frac mn=p-1+\frac1u.}\]
Thus \(a/n=1/u\), proving divisibility.

For a semistable tensor, the upper functional is the format bound \(n^\rho m^{1-\rho}\). At an interior weight, attaining this bound requires both marginals to be uniform. Failure of divisibility excludes every such maximal-support witness. Since only finitely many support patterns occur, the inequality is strict. \(\square\)

The example of Theorem 1 has \(a=2\) and \(n=3\). The divisibility condition is necessary for an individual tensor; the argument does not assert that it is sufficient for all semistable tensors.

\subsection{The sharp bound}

For the rest of this section, assume \(p\geq2\) and \((p-1)n<m\leq pn\). Write
\[\fitmath{a=m-(p-1)n,\qquad n=aq+b,\qquad 0\leq b<a.}\]
Define
\[\fitmath{\begin{aligned}
L_\rho(n,m,p)
={}&(a-b)q^\rho\bigl((p-1)q+1\bigr)^{1-\rho}\\
&+b(q+1)^\rho
\bigl((p-1)(q+1)+1\bigr)^{1-\rho}.
\end{aligned}}\tag{14}\]

\textbf{Theorem 6.} For every nonzero tensor of the specified format over any field,
\[\fitmath{\zeta_\theta(T)\leq L_\rho(n,m,p).}\]
The bound is attainable in every such format. If \(0<\rho<1\) and \(b>0\), then
\[\fitmath{L_\rho(n,m,p)<n^\rho m^{1-\rho}.}\]

\textbf{Proof.} At the endpoints, the inequality follows from the numbers of available coordinates. Assume \(0<\rho<1\).

Define
\[\fitmath{f(t)=t^{1-\rho},
\qquad c_d=p-1+\frac1d\quad(d\geq1).}\]
Let \(\ell(t)=A+Bt\) be the affine function through
\[\fitmath{(c_q,f(c_q)),\qquad(c_{q+1},f(c_{q+1})).}\]
The function \(f\) is strictly increasing and strictly concave, with \(f(0)=0\). Consequently, \(A,B>0\), and
\[\fitmath{f(t)\leq\ell(t)
\qquad\text{for }t\notin(c_{q+1},c_q),\quad t\geq0.}\tag{15}\]
The inequality is strict except at the two secant endpoints, and it reverses strictly inside the open interval.

Fix a maximal-support projection and ignore its isolated vertices. Write \((u_j,v_j)\) for the dimensions of its nontrivial connected components. By (12), every \(v_j/u_j\) is either at most \(p-1\) or equal to some \(c_d\). In particular, none belongs to the interval excluded by (15).

Let \(\eta_j\) be the mass of component \(j\) under any edge distribution \(Q\). The component label is determined by either endpoint. The entropy chain rule and the marginal entropy bounds within components give
\[\fitmath{\begin{aligned}
&\rho H_2(Q_1)+(1-\rho)H_2(Q_2)\\
&\quad\leq H_2(\eta)
+\sum_j\eta_j\log_2(u_j^\rho v_j^{1-\rho})\\
&\quad\leq\log_2\sum_j u_j^\rho v_j^{1-\rho}.
\end{aligned}}\]
The last inequality is nonnegativity of relative entropy with respect to the component distribution proportional to \(u_j^\rho v_j^{1-\rho}\).

It follows that
\[\fitmath{\begin{aligned}
2^{h_\theta(M_B)}
&\leq\sum_j u_j f(v_j/u_j)\\
&\leq\sum_j(Au_j+Bv_j)\\
&\leq An+Bm.
\end{aligned}}\tag{16}\]
The positivity of \(A,B\) justifies the final bound even in the presence of isolated vertices.

Now
\[\fitmath{\begin{aligned}
n&=(a-b)q+b(q+1),\\
m&=(a-b)((p-1)q+1)\\
&\quad+b((p-1)(q+1)+1).
\end{aligned}}\]
Since the secant agrees with \(f\) at the two indicated ratios, \(An+Bm\) equals (14).

If \(b>0\), then
\[\fitmath{c_{q+1}<\frac mn<c_q.}\]
Strict concavity gives
\[\fitmath{An+Bm=n\ell(m/n)<nf(m/n)=n^\rho m^{1-\rho}.}\]

The construction in Lemma 6 below attains the bound in every specified format. \(\square\)

\subsection{A construction attaining the bound}

\textbf{Lemma 6.} Let \(d=pn-m=n-a\), and suppose \(C:X\otimes Z\to Y\) is surjective. If there are ordered bases of \(X,Z\) in which \(\ker C\) has a basis
\[\fitmath{g_i=x_i\otimes z_2+x_{i+a}\otimes z_1
+\sum_{k=3}^p u_{ik}\otimes z_k,
\qquad 1\leq i\leq d,}\tag{17}\]
where \(u_{ik}\in X\) are arbitrary, then
\[\fitmath{\zeta_\theta(T)=L_\rho(n,m,p)
\qquad(0\leq\rho\leq1).}\]
The same bases of \(X,Z\), together with one ordered output basis, attain these values simultaneously. For \(d=0\), condition (17) means that the kernel is zero.

\textbf{Proof.} Assign integer heights to the \(n\times p\) cells by
\[\fitmath{\begin{aligned}
h_{i1}&=m+1-i,\\
h_{i2}&=m+1-i-a,\\
h_{ik}&=(p-k+1)n+1-i\qquad(k\geq3).
\end{aligned}}\]
These heights strictly decrease in each coordinate. Their set of values is \([m]\), and the only ties are
\[\fitmath{h_{i2}=h_{i+a,1},
\qquad 1\leq i\leq d.}\]

Delete the cells \((i,2)\) for \(1\leq i\leq d\). By (17), the images of the deleted cells are linear combinations of the retained cell images. The \(m\) remaining vectors therefore span \(Y\) and form a basis. Number this basis by the assigned heights.

For each deleted cell, relation (17) expresses its image with coefficient \(-1\) on the retained cell of the same height. All other terms come from cells with \(k\geq3\), whose heights are smaller. Thus the assigned height of every cell is its actual greatest nonzero output coordinate.

Strict decrease along the two cell coordinates makes all triples \((i,h_{ik},k)\) globally maximal. Each row has \(p\) neighbors. The only shared columns connect rows \(i\) and \(i+a\).

Consequently, the row sets of the components are the residue classes modulo \(a\), with consecutive rows in each class connected through a shared column. There are \(a-b\) paths on \(q\) rows and \(b\) paths on \(q+1\) rows.

A path on \(u\) rows uses
\[\fitmath{pu-(u-1)=(p-1)u+1}\]
columns. For every nonempty set \(S\) of its rows, at most \(|S|-1\) shared columns connect two members of \(S\), since the row connections form a path. Therefore
\[\fitmath{\begin{aligned}
|N(S)|
&\geq p|S|-(|S|-1)\\
&=(p-1)|S|+1\\
&\geq\left(p-1+\frac1u\right)|S|.
\end{aligned}}\]
Each component is balanced by Lemma 1.

Combine the balanced component distributions with masses proportional to
\[\fitmath{u^\rho\bigl((p-1)u+1\bigr)^{1-\rho}.}\]
Their weighted marginal entropy is the logarithm of (14). Theorem 6 supplies the reverse bound. \(\square\)

Taking all \(u_{ik}=0\) in (17) and defining \(C\) to be the natural quotient by the span of those kernel vectors proves attainability in Theorem 6 over every field. This construction of an extremizer does not itself require semistability.

\subsection{A family of stable extremizers}

\textbf{Theorem 7.} Suppose
\[\fitmath{n\geq2,\qquad 1\leq d<n,\qquad
p\geq n+d-1,\qquad m=pn-d.}\]
Let \(X=\mathbb F^n\), \(Z=\mathbb F^p\), with bases \(x_i,z_k\). Define
\[\fitmath{g_\ell=\sum_{i=1}^n x_i\otimes z_{n+\ell-i},
\qquad 1\leq\ell\leq d,}\]
and put
\[\fitmath{R=\operatorname{span}\{g_1,\ldots,g_d\},
\qquad Y=(X\otimes Z)/R.}\]
The tensor associated with the natural quotient map \(C:X\otimes Z\twoheadrightarrow Y\) is stable and satisfies
\[\fitmath{\zeta^\theta(T)=n^\rho m^{1-\rho},
\qquad
\zeta_\theta(T)=L_\rho(n,m,p)}\]
for all \(0\leq\rho\leq1\). If \(n-d\nmid n\), the inequality is strict throughout the open edge.

\textbf{Proof.} The tensors \(g_\ell\) are supported on different antidiagonals and are linearly independent.

Identify \(z_k\) with the polynomial \(t^{k-1}\). For a nonzero combination
\[\fitmath{g=\sum_{\ell=1}^d c_\ell g_\ell,
\qquad
P(t)=\sum_{\ell=1}^d c_\ell t^{\ell-1},}\]
the \(i\)-th row of \(g\) corresponds to \(t^{n-i}P(t)\). These polynomials have degree at most \(n+d-2<p\).

A linear dependence among the rows would give
\[\fitmath{P(t)\sum_{i=1}^n\alpha_i t^{n-i}=0}\]
for coefficients \(\alpha_i\) not all zero. This is impossible because \(P\ne0\) and \(\mathbb F[t]\) has no zero divisors. Every nonzero element of \(R\) therefore has matrix rank \(n\).

For every proper subspace \(L<X\),
\[\fitmath{R\cap(L\otimes Z)=0,
\qquad
\dim\mathcal A L=p\dim L.}\]
When \(L\ne0\), this exceeds \((pn-d)\dim L/n\). Surjectivity proves stability and hence the asserted upper value.

To compute the lower functional, let \(a=n-d\). Reorder the third basis so that its first two vectors are
\[\fitmath{z'_1=z_d,\qquad z'_2=z_n,}\]
followed by the remaining original basis vectors in any order. They are distinct because \(d<n\).

In \(g_\ell\), the coefficient of \(z_n\) is \(x_\ell\), and the coefficient of \(z_d\) is \(x_{\ell+a}\). The kernel basis thus has the form (17). Lemma 6 gives the lower value.

Finally, \(a=n-d\), so \(n-d\nmid n\) is equivalent to \(b>0\) in (14). Strictness follows from Theorem 6. \(\square\)

For \(d=1\), this gives a particularly simple family. Whenever \(n\geq3\), \(p\geq n\), and \(m=np-1\), the constructed tensors satisfy
\[\fitmath{\begin{aligned}
\zeta^\theta(T)&=n^\rho(np-1)^{1-\rho},\\
\zeta_\theta(T)&=
2^\rho(2p-1)^{1-\rho}+(n-2)p^{1-\rho}.
\end{aligned}}\]
Since \(n-1\nmid n\), every member of this family separates the functionals at all interior weights.

\section{Attaining the rectangular bound through the kernel}

The preceding construction puts two specified terms into each kernel relation. We next characterize when an arbitrary surjection admits an extremal maximal support in the range where components of one or two rows suffice.

\subsection{Expansion of the kernel representation}

Let \(C:X\otimes Z\twoheadrightarrow Y\) be surjective, with
\[\fitmath{K=\ker C,\qquad d=pn-m>0.}\]
For \(\alpha\in Z^*\), define
\[\fitmath{P_\alpha:K\to X,\qquad
P_\alpha(g)=(\operatorname{id}_X\otimes\alpha)g.}\]
These maps form the kernel representation \(P:K\otimes Z^*\to X\). Write \(\mathcal P S\) for the span of their images on \(S\leq K\).

Semistability of \(C\) is equivalent to semistability of \(P\). Indeed, (1) is equivalent to
\[\fitmath{\begin{aligned}
\dim(K\cap(L\otimes Z))
&=p\dim L-\dim\mathcal A L\\
&\leq\frac dn\dim L
\qquad(L\leq X).
\end{aligned}}\tag{18}\]
For \(S\leq K\), set \(L=\mathcal P S\). Since \(S\subseteq K\cap(L\otimes Z)\), condition (18) gives
\[\fitmath{\dim\mathcal P S\geq\frac nd\dim S.}\tag{19}\]
Conversely, applying (19) to \(S=K\cap(L\otimes Z)\), whose contraction images lie in \(L\), gives (18).

\subsection{Two selected positions per kernel relation}

\textbf{Theorem 8.} Let \(p\geq2\), let \(C:X\otimes Z\twoheadrightarrow Y\), and suppose
\[\fitmath{0<d=pn-m\leq n/2.}\]
Fix the ordered third-factor basis \(\mathbf z\). The following statements are equivalent.

\par\noindent 1. Some ordered bases of \(X,Y\), together with \(\mathbf z\), attain the format bound
\[\fitmath{d\,2^\rho(2p-1)^{1-\rho}
+(n-2d)p^{1-\rho}}\tag{20}\]
on maximal support for some \(0<\rho<1\).
\par\noindent 2. The kernel representation satisfies
\[\fitmath{N_2(P;\mathbf z^\dagger)=2d.}\]

If these conditions hold, one choice of the first two bases attains (20) for every \(0\leq\rho\leq1\).

\textbf{Proof.} First assume the second statement. Take bases \(g_1,\ldots,g_d\) of \(K\) and \(u_1,\ldots,u_n\) of \(X\) realizing the capacitated matching. Write \(w_k=z_{p+1-k}\), so that
\[\fitmath{g_r=\sum_{i,k}a_{rik}u_i\otimes w_k.}\]
The matching selects two maximal positions of the coefficient array for each \(r\), and all \(2d\) selected output indices \(i\) are distinct.

For a cell \(c=(i,k)\), put
\[\fitmath{R(c)=\max\{r:\exists c'\succeq c,\ a_{r,c'}\ne0\},}\]
using zero for an empty set. If \(c\) is selected in row \(r\), then
\[\fitmath{R(c)=r,\qquad R(c')<r\quad(c'\succ c).}\]

Assign heights so that smaller values of \(R\) receive larger heights. Within each layer \(R=r\) for \(r\geq1\), give the two selected positions the same highest height of that layer. Assign distinct smaller heights to the remaining cells in larger-cell-first order. In the layer \(R=0\), assign distinct heights in larger-cell-first order.

This construction satisfies
\[\fitmath{c'\succ c\quad\Longrightarrow\quad h(c')>h(c).}\]
For cells in different layers this follows from the definition of \(R\); within a layer it follows from the chosen order and the fact that no cell strictly dominating a selected position belongs to its layer. The only ties are the \(d\) selected pairs. There are exactly \(np-d=m\) distinct heights, which we number from one to \(m\).

In each relation \(g_r\), the highest-height nonzero terms are precisely its two selected cells. Indeed, all its nonzero cells have \(R\geq r\), and its selected cells are highest in layer \(r\).

Delete one cell from each tied pair. Use the kernel relations in increasing order of their highest heights to express every deleted image in terms of the retained cell images. Each step uses the retained cell of the same height with a nonzero coefficient and cells of strictly smaller height. The \(m\) retained images span \(Y\), hence form a basis, and the actual highest output coordinate of every cell equals its assigned height.

Reverse the \(u\)-basis and reverse the \(w\)-basis back to the original prescribed order \(\mathbf z\). Heights now decrease strictly in the two cell coordinates. All \(np\) cell maxima are therefore globally maximal triples.

The tied pairs involve \(2d\) distinct rows. Thus the projected graph consists of \(d\) components of dimensions \((2,2p-1)\) and \(n-2d\) components of dimensions \((1,p)\). Each is balanced: in a two-row component each row has \(p\) neighbors and the union has \(2p-1\) neighbors. Combining the balanced component distributions with the optimal masses of Lemma 2 gives (20) for all weights.

Conversely, suppose the first statement holds. If \(d<n/2\), the two secant endpoints used in Theorem 6 are \(p\) and \(p-1/2\). Equality in (20) forces equality at every step of (16). The positive secant coefficients exclude isolated vertices, and strict concavity forces every component ratio to be one of the two endpoints. By (12), the component dimensions are precisely
\[\fitmath{(1,p)\quad\text{or}\quad(2,2p-1).}\]

If \(d=n/2\), attaining (20) means attaining the uniform-marginal bound. Equations (12)--(13) then force every component to have dimensions \((2,2p-1)\).

In either case, each component attains the upper edge-count bound \(e\leq pu\), since its connectivity lower bound is \(u+v-1=pu\). Every row has degree \(p\). Hence every one of the \(np\) cells contributes a maximal triple, and its highest output coordinate is strictly decreasing along both cell coordinates.

Each column is used either once or by exactly two different rows. There are \(d\) shared columns, and their \(2d\) incident rows are distinct.

Select one representative cell for each output coordinate. Their images have distinct highest coordinates and form a basis of \(Y\). Express the other \(d\) cell images in that basis. Triangularity by highest coordinate ensures that each resulting kernel relation has exactly two highest-height terms, the associated tied cells, and all other terms have smaller height.

The relations are independent because each has a distinct nonrepresentative cell as a pivot. They form a basis of \(K\). Order this basis by nonincreasing tied height, and reverse the original \(X\)-basis and the dual third-factor order for the kernel representation.

In these orders, the two highest-height terms of each relation are maximal triples of the kernel representation. Increasing either of the last two coordinates would require strictly greater original height, whereas increasing the kernel-basis index decreases the highest available height of that relation. The selected \(2d\) output coordinates are distinct. They give a feasible matching of size \(2d\), proving the second statement. \(\square\)

\textbf{Corollary 2.} Suppose \(p\geq3\), \(C\) is semistable, and
\[\fitmath{0\leq d=pn-m\leq\frac{n}{p-1}.}\]
For every prescribed ordered third-factor basis, one can choose the first two bases to attain
\[\fitmath{\zeta_\theta(T)
=d\,2^\rho(2p-1)^{1-\rho}
+(n-2d)p^{1-\rho}.}\]
Moreover,
\[\fitmath{\zeta^\theta(T)=n^\rho m^{1-\rho}.}\]

\textbf{Proof.} If \(d=0\), \(C\) is an isomorphism. Use all cell images as an output basis, assigning distinct heights decreasing in both cell coordinates.

Suppose \(d>0\). By (19), the kernel representation satisfies
\[\fitmath{\dim\mathcal P S\geq\frac nd\dim S
\geq(p-1)\dim S.}\]
Applying Corollary 1 to \(P\) yields
\[\fitmath{N_{p-1}(P;\mathbf z^\dagger)=(p-1)d.}\]
Every kernel row is used \(p-1\) times. Retaining two of its edges gives \(N_2(P;\mathbf z^\dagger)=2d\).

Since \(p\geq3\), the assumed range gives \(d\leq n/2\). Theorem 8 proves the lower-functional assertion, while semistability gives the upper-functional assertion. \(\square\)

In particular, for \(p=3\), this computes the lower functional of every semistable matrix space with
\[\fitmath{\frac{5n}{2}\leq m\leq3n.}\]

\section{Two slices and the limits of fixed-order witnesses}

\subsection{Universal equality with at most two slices}

\textbf{Theorem 9.} Over every field, if \(p=\dim Z\leq2\), then every nonzero tensor satisfies
\[\fitmath{\zeta_\theta(T)=\zeta^\theta(T)
\qquad(0\leq\rho\leq1).}\]
An arbitrary ordered basis of \(Z\) may be fixed in advance.

\textbf{Proof.} By Theorem 2, it suffices to construct a balanced maximal-support projection for every semistable quotient, using the given third-factor basis throughout.

With one slice, a reduced semistable map is an isomorphism. With two slices, square blocks are covered by Theorem 3.

We can transpose all arrows to exchange the first two dimensions. To verify that semistability is preserved, let \(M\leq Y^*\), and set
\[\fitmath{L=\left(\sum_k A_k^*M\right)^\perp.}\]
Then \(\mathcal A L\subseteq M^\perp\). Substituting into (1) gives
\[\fitmath{\dim\sum_k A_k^*M\geq\frac nm\dim M.}\tag{21}\]
Transposition exchanges the two coordinates of the support and hence preserves balancedness after exchanging the dimensions. It therefore suffices to treat \(m>n\).

Let \(A,B:X\to Y\) be the two given maps, with \(A\) having the higher third coordinate. The map
\[\fitmath{X\oplus X\longrightarrow Y,\qquad
(x,x')\longmapsto Ax+Bx'}\]
is surjective. Its kernel \(K\) has dimension \(d=2n-m<n\). Let \(P,Q:K\to X\) be the coordinate projections. When \(d>0\), (18)--(19) show that this ordered pair is semistable.

We prove by induction on \(n\) that \(m-n\mid n\) and that the original pair is a direct sum of equal-length chains of the form
\[\fitmath{Aw_i=v_i,\qquad Bw_i=v_{i+1},
\qquad 1\leq i\leq q.}\tag{22}\]

If \(d=0\), then \(m=2n\) and the displayed surjection is an isomorphism. It gives \(n\) chains of length one.

If \(d>0\), apply induction to \(P,Q:K\to X\). Since \(n-d=m-n\), the resulting pair has \(m-n\) equal-length chains. In one such chain, write
\[\fitmath{Ph_i=u_i,\qquad Qh_i=u_{i+1}.}\]
The defining kernel relation gives
\[\fitmath{Au_i+Bu_{i+1}=0.}\]
Reverse the chain of \(u\)-vectors and alternate their signs to obtain \(w_1,\ldots,w_q\) with
\[\fitmath{Bw_i=Aw_{i+1}\qquad(1\leq i<q).}\]
The sign change is harmless in characteristic two.

Set \(v_i=Aw_i\) for \(1\leq i\leq q\), and \(v_{q+1}=Bw_q\). Perform this construction across all chains. These output vectors span \(AX+BX=Y\), and their number is
\[\fitmath{n+(m-n)=m.}\]
They form a basis, proving (22). The chain lengths are equal, and their number is \(m-n\), so \(m-n\mid n\).

Within each chain, put \(w_1,\ldots,w_q\) in decreasing input order and \(v_1,\ldots,v_{q+1}\) in increasing output order. Its support triples in local coordinates are
\[\fitmath{(q+1-i,i,2),\qquad(q+1-i,i+1,1).}\]
They all have coordinate sum \(q+3\) and hence are maximal. Order different chains oppositely on input and output, so that no triple of one chain dominates a triple of another.

Every row of a chain is adjacent to two consecutive columns. For any nonempty set \(S\) of its rows,
\[\fitmath{|N(S)|\geq|S|+1
\geq\frac{q+1}{q}|S|.}\]
Thus every chain is balanced. All chains have the same ratio, so their union is balanced as well.

The construction used the given ordered pair of slices, without recombining them. Theorem 2 completes the proof for arbitrary tensors. \(\square\)

\subsection{A stable rectangle that requires changing the third basis}

The freedom to prescribe the third-factor basis in Theorems 3 and 9 does not extend to all stable rectangular spaces.

Take \(X=\mathbb F^2\), \(Y=\mathbb F^3\), and define
\[\fitmath{\begin{aligned}
A_1(s,t)&=s y_1,\\
A_2(s,t)&=t y_2,\\
A_3(s,t)&=(s+t)y_3.
\end{aligned}}\]
Every nonzero vector makes at least two of the three linear forms nonzero. Thus the image of every input line has dimension at least two, strictly greater than \(3/2\), and the entire matrix space is stable.

Fix the displayed slices in their given order. For an arbitrary input basis, let \(v\) be its higher-numbered vector. At most one of the three linear forms vanishes on \(v\).

For each of the other rank-one slices, every nonzero entry of the lower-numbered input row is dominated by a nonzero entry of the higher-numbered row at the same output coordinate and in the same slice. This remains true under any output basis change. The lower-numbered row therefore has maximal-support degree at most one, violating the balancedness requirement \(3/2\).

Nevertheless, a changed third-factor basis gives equality. Use the highest and next-highest slices
\[\fitmath{A=A_1+A_2,\qquad B=A_2+A_3,}\]
and take \(A_2\) as the lowest slice. These three maps form a basis of the original arrow space.

Let
\[\fitmath{u=(-1,1),\qquad v=(0,1).}\]
Then \(Bu=Av=y_2\), and the vectors
\[\fitmath{Au=-y_1+y_2,\qquad Av=y_2,\qquad Bv=y_2+y_3}\]
are linearly independent. Take them, in that order, as the output basis and place \(u,v\) at the higher and lower input positions, respectively.

The two highest slices have the maximal positions
\[\fitmath{(2,1,3),\quad(1,2,3),\quad
(2,2,2),\quad(1,3,2).}\]
All four have coordinate sum six, and the lowest slice cannot dominate them. Their projected neighborhoods are \(\{1,2\}\) and \(\{2,3\}\), a balanced graph.

This example works over every field. It shows why Theorem 2 asks for the existence of a common third-factor flag rather than allowing that flag to be prescribed arbitrarily.

\subsection{A square counterexample without semistability}

The square hypothesis alone also does not suffice. Let \(A_k:\mathbb F^3\to\mathbb F^8\) be the arrows of Theorem 1, and define
\[\fitmath{S_k=A_k^*\oplus A_k:
(\mathbb F^8)^*\oplus\mathbb F^3
\longrightarrow
(\mathbb F^3)^*\oplus\mathbb F^8.}\]
The two blocks use the same third factor, giving a tensor \(S\) of format \(11\times11\times3\).

The transposed block is semistable by (21). The two blocks have dimension pairs \((8,3)\) and \((3,8)\), with increasing ratios \(3/8<8/3\). They give a filtration to which Proposition 2 applies:
\[\fitmath{\zeta^\theta(S)
=8^\rho3^{1-\rho}+3^\rho8^{1-\rho}.}\]
Theorem 2 already implies strict inequality at interior weights. In fact,
\[\fitmath{\begin{aligned}
\zeta_\theta(S)
={}&3^\rho+5^\rho2^{1-\rho}\\
&+2^\rho5^{1-\rho}+3^{1-\rho}.
\end{aligned}}\tag{23}\]

For the upper bound in (23), apply Lemma 3 to adapt arbitrary bases to the two-block filtration without changing maximal support. In the first diagonal block, the transposed counting argument from Theorem 1 finds two columns whose combined row neighborhood within the block has size at most five. Enlarge that neighborhood to five rows. The remaining three rows can connect within the block only to the remaining column.

In the second diagonal block, the original argument yields dimensions \((2,5)\) and \((1,3)\). Altogether, the global maximal support satisfies the ordered partition condition of Lemma 2 with four dimension pairs
\[\fitmath{(3,1),\quad(5,2),\quad(2,5),\quad(1,3),}\]
whose ratios obey
\[\fitmath{\frac13<\frac25<\frac52<3.}\]
Lemma 2 gives the desired upper bound.

For attainment, use the witness basis of Theorem 1 and its transpose, with the same third-factor basis. Order the two blocks oppositely on input and output. The selected maximal positions in both blocks survive globally. Mixing their four balanced component distributions with the optimal masses gives (23).

Every slice combination of \(S\) has rank at most \(3+3=6<11\). The space is not semistable: its first eight-dimensional input block maps into only three output dimensions. This demonstrates the necessity of semistability in the square matching theorem.

\section{Generic tensors}

We now classify the formats in which a generic tensor has a strict single-copy gap. Throughout this section, \(\mathbb F\) is algebraically closed, with no restriction on its characteristic. A property is generic if it holds on a nonempty Zariski open subset of the relevant affine tensor space.

We may exchange the first two factors, so assume \(1\leq n\leq m\).

\textbf{Theorem 10.} Fix \(n,m,p\) with \(1\leq n\leq m\) and \(p\geq1\).

For every prescribed ordered third-factor basis, there is a nonempty Zariski open set of tensors such that each tensor in the set admits ordered bases of the first two factors attaining, simultaneously for all \(0\leq\rho\leq1\),
\[\fitmath{\zeta_\theta(T)=
\begin{cases}
n^\rho(pn)^{1-\rho},
&m\geq pn,\\[2mm]
n^\rho m^{1-\rho},
&n\leq m\leq(p-1)n,\\[2mm]
L_\rho(n,m,p),
&(p-1)n<m<pn.
\end{cases}}\tag{24}\]
Empty ranges are ignored. The open set is allowed to depend on the prescribed third-factor basis.

If \(p\leq2\), equality of the two support functionals holds for every nonzero tensor. If \(p\geq3\), a generic tensor satisfies strict inequality for every \(0<\rho<1\) if and only if
\[\fitmath{(p-1)n<m<pn,
\qquad m-(p-1)n\nmid n.}\tag{25}\]
In every other format, a generic tensor satisfies equality throughout the edge.

The proof uses three auxiliary results. The first allows us to certify nonempty open sets by a differential calculation without a characteristic-zero assumption.

\subsection{Polynomial maps with a surjective differential}

\textbf{Lemma 7.} Let \(F:\mathbb F^s\to\mathbb F^t\) be a polynomial map over an algebraically closed field. Suppose its differential has rank \(t\) at \(x_0\), and \(g\) is a polynomial with \(g(x_0)\ne0\). Then
\[\fitmath{F(\{x:g(x)\ne0\})}\]
contains a nonempty Zariski open subset of \(\mathbb F^t\).

\textbf{Proof.} Restrict the source to a \(t\)-dimensional affine subspace through \(x_0\) on which the differential is invertible. We may assume \(s=t\). Translate the source and target so that the point and its image are zero.

The coordinate polynomials \(F_1,\ldots,F_t\) are algebraically independent. Otherwise, take a nonzero relation \(P(F)=0\) and consider the lowest-degree nonzero homogeneous part of \(P\). The lowest-degree part after composition with \(F\) is its composition with the invertible linear part of \(F\), and so cannot vanish.

It follows that \(\mathbb F(x_1,\ldots,x_t)\) is a finite algebraic extension of \(\mathbb F(F_1,\ldots,F_t)\). For algebraicity, any \(t+1\) rational functions of \(t\) variables are algebraically dependent: after clearing denominators, the \(\Omega(N^{t+1})\) monomials of degree at most \(N\) in those functions lie in a polynomial space of dimension \(O(N^t)\). Algebraic independence of the \(F_i\) then makes each \(x_i\) algebraic over their rational function field. There are only finitely many generators.

Choose monic algebraic equations for \(x_1,\ldots,x_t,g^{-1}\) over \(\mathbb F(F_1,\ldots,F_t)\). Some nonzero polynomial \(f\) clears the denominators of all their coefficients upon localization at \(f(F)\). Consequently, with
\[\fitmath{\begin{aligned}
R&=\mathbb F[F_1,\ldots,F_t,1/f(F)],\\
S&=R[x_1,\ldots,x_t,1/g],
\end{aligned}}\]
the ring \(S\) is a finite \(R\)-module: the monic equations reduce powers of each generator to bounded degree.

For any \(y\) satisfying \(f(y)\ne0\), let
\[\fitmath{\mathfrak m=(F_1-y_1,\ldots,F_t-y_t)\subset R.}\]
Algebraic independence makes this a maximal ideal. We claim that \(S/\mathfrak m S\ne0\).

Otherwise, \(\mathfrak m S=S\). Choose a finite column of module generators \(\mathbf s\) that includes \(1\). There is a matrix \(M\) with entries in \(\mathfrak m\) such that \(\mathbf s=M\mathbf s\). Multiplying by the adjugate of \(I-M\) gives
\[\fitmath{\det(I-M)\mathbf s=0.}\]
Since \(1\) is among the generators, \(\det(I-M)=0\), contradicting its residue \(1\) modulo \(\mathfrak m\).

The nonzero algebra \(S/\mathfrak m S\) is finite-dimensional over \(\mathbb F\). A quotient by one of its maximal ideals is a finite field extension of \(\mathbb F\), hence equals \(\mathbb F\). The images of the \(x_i\) give a point \(x\) satisfying \(F(x)=y\), and the presence of \(1/g\) ensures \(g(x)\ne0\).

Thus the nonempty principal open set \(f(y)\ne0\) lies in the required image. \(\square\)

\subsection{A generic ordered pair of maps}

\textbf{Lemma 8.} Let \(r,a\geq1\). For a generic ordered pair
\[\fitmath{A,B:\mathbb F^r\longrightarrow\mathbb F^{r+a},}\]
there exist input and output bases in which
\[\fitmath{Ax_i=y_i,\qquad Bx_i=y_{i+a},
\qquad 1\leq i\leq r.}\tag{26}\]
No linear recombination of the two maps is needed.

\textbf{Proof.} If \(a\geq r\), the \(2r\) column vectors of the two maps are generically independent. They can be completed to an output basis in the prescribed positions.

Suppose \(a<r\). Fix the maps \(A_0,B_0\) in (26) and consider the polynomial map
\[\fitmath{(G,H)\longmapsto(HA_0G,HB_0G).}\]
Its differential at the identity has kernel identified, by taking \(\dot G=-U,\dot H=V\), with pairs satisfying
\[\fitmath{VA_0=A_0U,\qquad VB_0=B_0U.}\tag{27}\]

Write \(r=qa+b\), where \(0\leq b<a\). Since \(A_0X+B_0X=Y\), the map \(V\) is uniquely determined by \(U\) whenever it exists.

The overlaps
\[\fitmath{A_0x_{i+a}=B_0x_i
\qquad(1\leq i\leq r-a)}\]
require \(Ux_{i+a}\) to be obtained by shifting the coordinates of \(Ux_i\) forward by \(a\), with the last \(a\) coordinates zero before each shift. Starting from a column \(j\leq a\), there are \(q\) successive shifts if \(j\leq b\), and \(q-1\) if \(j>b\).

Thus \(Ux_j\) may be chosen freely in the first \(b\) input coordinates for \(j\leq b\), and in the first \(a+b\) coordinates for \(j>b\). All other columns are determined by the shifts. Conversely, these choices satisfy all overlap conditions and determine \(V\).

The differential kernel therefore has dimension
\[\fitmath{b^2+(a-b)(a+b)=a^2.}\]
Its rank is
\[\fitmath{r^2+(r+a)^2-a^2=2r(r+a),}\]
the dimension of the space of ordered pairs.

Apply Lemma 7 with the additional condition \(\det G\det H\ne0\). The image of invertible changes of basis contains a nonempty open set, proving the claim. \(\square\)

\subsection{Triangularizing a corner of a third map}

The pair normal form may consist of chains of different lengths. In the intermediate rectangular range, a third map will provide the extra edges needed to balance the marginals.

\textbf{Lemma 9.} Let \(1\leq a<n\). For a generic ordered triple
\[\fitmath{A,B,D:\mathbb F^n\longrightarrow\mathbb F^{n+a},}\]
there are ordered input and output bases such that
\[\fitmath{Ax_i=y_i,\qquad Bx_i=y_{i+a}}\]
and the \(a\times a\) corner
\[\fitmath{\bigl([y_{n+r}]Dx_i\bigr)_{1\leq r,i\leq a}}\tag{28}\]
is upper triangular with nonzero diagonal. Here \([y_j]v\) denotes the coefficient of \(y_j\) in \(v\).

\textbf{Proof.} Fix \(A_0,B_0\) in the form (26). Let \(\mathcal T\) be the linear space of maps whose corner (28) vanishes strictly below the diagonal. Consider
\[\fitmath{(G,H,D')\longmapsto
(HA_0G,HB_0G,HD'G),
\qquad D'\in\mathcal T.}\tag{29}\]

Write
\[\fitmath{n=qa+b,\qquad 0\leq b<a,\qquad c=a-b.}\]
Choose \(s\in\mathbb F^\times\) with
\[\fitmath{s^k\ne1\qquad(1\leq k\leq a^2).}\]
Such an element exists because \(\mathbb F\) is infinite and the excluded elements form a finite union of root sets of nonzero polynomials.

Define
\[\fitmath{\Lambda=\operatorname{diag}(s,s^2,\ldots,s^a)}\]
and
\[\fitmath{D_0x_i=
\begin{cases}
s^iy_{n+i},&1\leq i\leq a,\\
0,&i>a.
\end{cases}}\]
At \((I,I,D_0)\), the differential of the first two components of (29) is surjective by the calculation in Lemma 8.

It remains to obtain arbitrary first-order variations of the strictly lower triangular part of (28) while keeping the first two maps fixed to first order. The free variation of \(D'\in\mathcal T\) supplies all other positions.

Take variations \(\dot H=V,\dot G=-U\) satisfying (27). In the parameterization from Lemma 8, choose the first \(a\) columns of \(U\) to be
\[\fitmath{U_{\mathrm{first}}=
\begin{pmatrix}
P&0\\
0&Q\\
0&J\\
0&0
\end{pmatrix}.}\]
The row block sizes are \(b,c,b,n-a-b\), and the column block sizes are \(b,c\). Here \(P,Q\) are arbitrary strictly lower triangular matrices of sizes \(b,c\), respectively, and \(J\) is an arbitrary \(b\times c\) matrix. These choices obey the coordinate restrictions of Lemma 8. Empty blocks are permitted.

Set
\[\fitmath{P_0=\begin{pmatrix}P&0\\0&Q\end{pmatrix}.}\]
The map \(V\) preserves \(A_0X\). On the quotient \(Y/A_0X\), in the order of coordinates \(y_{n+1},\ldots,y_{n+a}\), its induced matrix is
\[\fitmath{L=\begin{pmatrix}Q&0\\J&P\end{pmatrix}.}\]
To see this ordering, chains starting at \(j>b\) end at coordinates \(y_{j+qa}\), the first \(c\) quotient coordinates. The shifts of the \(Q\) and \(J\) blocks give, respectively, the first \(c\) and last \(b\) coordinates of these columns. Chains starting at \(j\leq b\) end at \(y_{j+(q+1)a}\), the last \(b\) quotient coordinates, where the shifted \(P\) block appears.

Thus \(L\) ranges over all strictly lower triangular \(a\times a\) matrices. The designated corner of the third-component variation \(VD_0-D_0U\) is
\[\fitmath{L\Lambda-\Lambda P_0.}\tag{30}\]

We show that the map from \(L\) to the strictly lower triangular part of (30) is invertible. Its domain and target have equal dimension, so it suffices to prove that its kernel is zero.

If \(i>j\) belong to different diagonal blocks of \(P_0\), the kernel equation gives \(s^jL_{ij}=0\). If they belong to the same block, define
\[\fitmath{\tau(r)=
\begin{cases}
r+c,&1\leq r\leq b,\\
r-b,&b<r\leq a.
\end{cases}}\]
The kernel equation becomes
\[\fitmath{L_{ij}=s^{i-j}L_{\tau(i),\tau(j)}.}\tag{31}\]

Suppose \(L_{ij}\ne0\). Iterating (31), the two indices must continue to belong to the same diagonal block at every step, since entries across different blocks vanish. Their difference \(i-j\) is consequently preserved. The permutation \(\tau\) is a cyclic translation modulo \(a\), so \(\tau^a\) is the identity. After \(a\) iterations,
\[\fitmath{L_{ij}=s^{a(i-j)}L_{ij},}\]
contrary to the choice of \(s\).

Hence (30) gives all strictly lower triangular variations. The full differential of (29) is surjective. Applying Lemma 7, with the product of \(\det G\), \(\det H\), and the designated diagonal entries of \(D'\) required to be nonzero, proves the result. \(\square\)

\subsection{Balanced witnesses in the intermediate range}

\textbf{Proof of Theorem 10.} We first prove (24) in the range
\[\fitmath{n\leq m\leq(p-1)n.}\]

Suppose \(m=tn\) is an integer multiple of \(n\). Generically, the \(tn\) column vectors of the highest \(t\) slices form a basis of \(Y\).

Label an input basis \(x_1,\ldots,x_n\), assigning \(x_i\) the actual first coordinate \(n+1-i\). Place the images of the highest slice in the lowest \(n\) output coordinates, those of the next-highest slice in the next \(n\), and so forth. Within each output block, use the order of \(x_1,\ldots,x_n\).

Every selected position is maximal. Within a slice, increasing the input coordinate decreases the output coordinate; any higher slice has strictly smaller output coordinates. Lower slices cannot dominate a selected position. There are \(t\) selected edges per row and one per column. Uniform edge mass gives uniform marginals.

Now suppose
\[\fitmath{m=tn+a,\qquad 1\leq a<n.}\]
The range under consideration implies \(1\leq t\leq p-2\).

Generically, the images of the highest \(t-1\) slices form a direct sum \(R\leq Y\) of dimension \((t-1)n\). In the quotient \(Y/R\), the next three slices
\[\fitmath{A=A_{p-t+1},\qquad B=A_{p-t},
\qquad D=A_{p-t-1}}\]
give a generic ordered triple of maps from dimension \(n\) to dimension \(n+a\).

For this last genericity assertion, choose a coordinate chart on which a fixed maximal minor of the highest \(t-1\) slices is nonzero. Quotient coordinates are rational functions of the matrix entries on this chart. Fixing those highest slices to be independent coordinate embeddings permits the three quotient maps to be specified arbitrarily. The preimage of the nonempty open condition in Lemma 9 therefore contains a nonempty open set in the original parameter space.

Apply Lemma 9 to choose bases with
\[\fitmath{Ax_i=y_i,\qquad Bx_i=y_{i+a}}\]
in the quotient. For \(1\leq i\leq a\), the greatest quotient output coordinate of \(Dx_i\) is \(n+i\).

In \(Y\), place the basis of \(R\) in lower-numbered coordinates and lifts of the quotient basis in higher-numbered coordinates. Order the independent slices forming \(R\) as in the integer-multiple case, using the input basis just chosen. Again \(x_i\) has actual first coordinate \(n+1-i\).

In local quotient coordinates, the following edges arise from global maximal triples:
\[\fitmath{\begin{aligned}
A_i&=(i,i) &&(1\leq i\leq n),\\
B_i&=(i,i+a) &&(1\leq i\leq n),\\
D_i&=(i,n+i) &&(1\leq i\leq a).
\end{aligned}}\tag{32}\]
Here the first label denotes the vector \(x_i\), rather than its actual reversed coordinate.

For maximality, the independent higher slices use only lower output indices. A position \(B_i\) cannot be dominated by an \(A\)-position because a candidate dominator must have \(i'\leq i\), whence \(i'<i+a\). For a designated \(D_i\)-position, the possible outputs of \(A\) and \(B\) at such inputs satisfy
\[\fitmath{i'+a\leq i+a<n+i.}\]
Within \(D\), the upper triangular corner in Lemma 9 excludes any dominator of a designated position. The remaining slices have smaller third coordinates.

We construct uniform marginals explicitly, using unnormalized column mass one. Give mass one to each designated edge in the independent-slice part.

In the quotient part, give the entire mass of column \(i\) to \(A_i\) for \(1\leq i\leq a\). For \(1\leq i\leq n\), define
\[\fitmath{w_i=\frac{i-\tfrac12}{n}.}\]
In column \(i+a\), assign mass \(w_i\) to \(B_i\). Assign the remaining mass \(1-w_i\) to \(A_{i+a}\) if \(i+a\leq n\), and to \(D_{i+a-n}\) otherwise.

Each column has total mass one. A row \(i>a\) receives quotient mass
\[\fitmath{w_i+1-w_{i-a}=1+\frac an.}\]
A row \(i\leq a\) receives
\[\fitmath{1+w_i+1-w_{n+i-a}=1+\frac an.}\]
Adding the \(t-1\) units from the independent slices gives every row mass \(t+a/n=m/n\). Division by \(m\) yields uniform marginals.

In both cases, maximal support attains the format bound. By (4) and the full-support entropy bound,
\[\fitmath{\zeta_\theta(T)=\zeta^\theta(T)=n^\rho m^{1-\rho}.}\tag{33}\]

\subsection{The high rectangular range}

Suppose now that
\[\fitmath{(p-1)n<m<pn,
\qquad a=m-(p-1)n,\qquad d=n-a.}\]
A generic \(C\) is surjective with kernel \(K\) of dimension \(d\).

Consider the second and first coordinate projections of its kernel,
\[\fitmath{P_2,P_1:K\longrightarrow X.}\]
Since \(n=d+a\), Lemma 8 gives, generically, bases of \(K,X\) in which
\[\fitmath{P_2g_i=x_i,\qquad P_1g_i=x_{i+a},
\qquad 1\leq i\leq d.}\tag{34}\]

We justify the passage from generic matrix pairs to generic kernels. Choose a pair of projections satisfying the nonempty open condition of Lemma 8. Both maps are injective in its normal form, so they can be used as the two corresponding coordinate components of an injection
\[\fitmath{\mathbb F^d\hookrightarrow X\otimes Z.}\]
Take its image as the kernel of a quotient map \(C_0\).

On a neighborhood given by a fixed nonzero maximal minor of \(C_0\), elimination produces a kernel basis whose entries are rational functions of \(C\). Apply a fixed invertible change to that kernel basis so that at \(C_0\) it is the basis just specified. The pullback of the open pair condition is then a nonempty open condition on the surjections in this chart.

Equation (34) is precisely the kernel condition (17), with the remaining coordinate components unrestricted. Lemma 6 gives
\[\fitmath{\zeta_\theta(T)=L_\rho(n,m,p)}\tag{35}\]
for generic \(T\), without changing the prescribed third basis.

\subsection{The remaining formats}

When \(m\geq pn\), a generic \(C\) is injective. Its image has dimension \(pn\), and after restricting the target to that image, the map is an isomorphism.

Use the \(np\) cell images as a basis of the image, with distinct heights strictly decreasing along both cell coordinates. All cells give maximal triples, each row has \(p\) neighbors, and the \(pn\) used output coordinates each occur once. By reduction and the entropy bounds,
\[\fitmath{\zeta_\theta(T)=\zeta^\theta(T)
=n^\rho(pn)^{1-\rho}.}\tag{36}\]
Equations (33), (35), and (36) establish the generic lower-functional formula (24). All the constructions used one choice of bases for the whole closed edge.

\subsection{When the generic inequality is strict}

Theorem 9 settles \(p\leq2\). Assume \(p\geq3\).

Outside the high rectangular range, (33) and (36) already prove generic equality. Inside that range, if \(a\mid n\), then \(b=0\) in (14), so
\[\fitmath{L_\rho(n,m,p)=n^\rho m^{1-\rho}.}\]
Equation (35) and the format bound imply equality.

It remains to show generic strictness when \(a\nmid n\). Set
\[\fitmath{\lambda=\frac mn,\qquad
\beta=\min\left\{\lambda,p-\frac12\right\}.}\]
We claim that a generic tensor satisfies
\[\fitmath{\dim\mathcal A L>\beta\dim L
\qquad(0\ne L<X).}\tag{37}\]

Fix integers \(1\leq l<n\) and \(0\leq j\leq\beta l\). Consider families of arrows for which some \(l\)-dimensional subspace \(L\leq X\) maps entirely into some \(j\)-dimensional subspace \(M\leq Y\).

For fixed \(L,M\), in adapted bases each arrow has \(l(m-j)\) independent zero constraints. The subspaces \(L,M\) can be represented by coordinate charts with \(l(n-l)\) and \(j(m-j)\) parameters, respectively. Therefore the number of parameters for such a family is at most
\[\fitmath{pnm-pl(m-j)+l(n-l)+j(m-j).}\]
The difference from the full parameter count \(pnm\) is at least
\[\fitmath{\begin{aligned}
&(m-j)(pl-j)-l(n-l)\\
&\qquad\geq l(n-l)\bigl(\beta(p-\beta)-1\bigr).
\end{aligned}}\tag{38}\]
Here \(m-j\geq\beta(n-l)\) and \(pl-j\geq(p-\beta)l\).

For completeness, the parameter count can be justified without a general dimension theorem. Cover the two spaces of subspaces by finitely many charts expressing each subspace as a graph over a coordinate subspace. In adapted bases, set the requisite matrix blocks to zero and let all other entries vary freely. Changing back to the original coordinates gives a rational parameterization on each chart. If its parameter count is smaller than \(pnm\), the coordinate functions are algebraically dependent by the monomial-counting argument of Lemma 7. Thus each image lies in the zero set of a nonzero polynomial. Finitely many such images lie in a proper closed subset.

Since
\[\fitmath{p-1<\beta\leq p-\frac12,\qquad p\geq3,}\]
we have
\[\fitmath{\beta(p-\beta)
\geq\left(p-\frac12\right)\frac12>1.}\]
The difference in (38) is strictly positive. Excluding the finitely many exceptional closed sets for \(l,j\), and requiring surjectivity of \(C\), gives a nonempty open set satisfying (37).

There are two cases.

If \(\lambda\leq p-1/2\), then \(\beta=\lambda\), so (37) and surjectivity establish stability. Proposition 3 and \(a\nmid n\) yield strict inequality for every interior weight.

If \(\lambda>p-1/2\), we need not assume generic semistability. By (37), together with
\[\fitmath{\dim\mathcal A X=m>\left(p-\frac12\right)n,}\]
the minimum expansion ratio in the construction of the semistable filtration is strictly larger than \(p-1/2\). Every quotient ratio consequently satisfies
\[\fitmath{p-\frac12<\lambda_s\leq p.}\]
The upper bound follows because there are only \(p\) arrows. Since the overall ratio \(m/n\) is strictly below \(p\), some quotient satisfies
\[\fitmath{p-\frac12<\lambda_s<p.}\]
For this quotient, put \(a_s=m_s-(p-1)n_s\). Then
\[\fitmath{\frac12<\frac{a_s}{n_s}<1.}\]
An integer strictly between \(n_s/2\) and \(n_s\) cannot divide \(n_s\). Proposition 3 excludes a balanced maximal-support projection for this semistable quotient. The common-basis criterion of Theorem 2 therefore excludes equality for the original tensor.

This completes the proof of (25) and of Theorem 10. \(\square\)

The quantifiers in the generic theorem matter. For example, a generic \(11\times11\times3\) tensor has an invertible slice and admits equality. The \(11\times11\times3\) tensor in (23) has a strict gap. Likewise, the theorem guarantees an open set for each prescribed third-factor basis, not necessarily one open set that works for every third-factor flag simultaneously.

\section{Conclusion}

The distinction between the two support functionals persists even when one marginal has zero weight. The zero-weight coordinate can be discarded from the entropy objective, but not from the maximality condition. Its dimension imposes a discrete degree constraint that is absent from the full-support optimization.

For the stable tensor of Theorem 1, subspace expansion makes every full-support projection balanced. Yet every maximal-support projection contains two rows whose neighborhood has size at most five. The resulting exact single-copy gap is
\[\fitmath{\begin{aligned}
\zeta^\theta(T)-\zeta_\theta(T)
={}&3^\rho8^{1-\rho}\\
&-2^\rho5^{1-\rho}-3^{1-\rho}>0
\end{aligned}}\]
for every \(0<\rho<1\).

Square semistable spaces avoid this obstruction through the existence of a perfect matching of maximal entries. More generally, equality is governed by the ability to balance the semistable quotients with a common third-factor flag. The rectangular entropy bound and the generic classification identify how dimension constraints can prevent that balancing, without asserting that divisibility alone decides equality for every individual tensor.

Thus, on each edge of the parameter simplex, the two vertices are the only weights guaranteeing single-copy equality for all nonzero finite-dimensional three-factor tensors.
\section*{Use of generative AI}
Zibo Diao organized the automated investigation. OpenAI Codex developed the mathematical arguments and prepared the manuscript. Google Gemini and Anthropic Claude reviewed the underlying draft. Codex assessed their comments. The proofs await independent human verification.
\section*{References}

\noindent\hangindent=1.6em\hangafter=1\makebox[1.6em][l]{[1]}Alman, Li, and Pratt. \emph{The edge of the asymptotic spectrum of tensors}. \href{https://arxiv.org/abs/2604.01386v2}{arXiv:2604.01386v2}.

\noindent\hangindent=1.6em\hangafter=1\makebox[1.6em][l]{[2]}Sakabe, Do\u{g}an, and Walter. \emph{Strassen's support functionals coincide with the quantum functionals}. \href{https://arxiv.org/abs/2601.21553v2}{arXiv:2601.21553v2}.

\noindent\hangindent=1.6em\hangafter=1\makebox[1.6em][l]{[3]}Barez. \emph{Tensor semistability and asymptotic slice rank over arbitrary fields}. \href{https://hexagonmath.org/2612.01299v1}{Hexagon 2612.01299v1}.
\end{document}